\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=1,unicode]{hyperref}
\hypersetup{pdftitle={Projectivity of compactified Jacobians of vine type on a fixed curve},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}

\newcommand{\eqr}[1]{\eqref{eq:#1}}
\newcommand{\sect}[1]{Section~\ref{sec:#1}}
\newcommand{\lem}[1]{Lemma~\ref{lem:#1}}
\newcommand{\prp}[1]{Proposition~\ref{prop:#1}}
\newcommand{\side}{\mathcal B}
\newcommand{\Jcal}{\mathcal J}
\newcommand{\PP}{\mathbb P}
\newcommand{\GG}{\mathbb G}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\sm}{\mathbin{\backslash}}
\newcommand{\lo}{\underline s}

\newcommand{\Lab}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathcal T}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Spec}{\operatorname{Spec}}
\title{Projectivity of compactified Jacobians\\of vine type on a fixed curve}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a fixed connected reduced projective curve over an algebraically closed field,
we prove that a compactified Jacobian of vine type is projective if and only if
its prescribed stability thresholds come from a numerical polarization. The
criterion allows strictly semistable sheaves and arbitrary curve singularities.

On a nodal curve it suffices to find one line bundle of positive degree on a
finite list of gluing curves. Using the degrees as weights in an average of
integers, we recover a rational polarization with an explicit denominator bound.
For a family of $1024$ stability conditions on six labeled components we show that
exactly $332$ give projective compactified Jacobians. In each of the other $692$
cases on a nodal curve with complete dual graph $K_6$, we exhibit four rational
curves whose sum is numerically trivial. The passage to
general curves uses finite maps from nodal expansions, specialization of gluing
curves and a comparison on a four-pointed rational component. A Grassmannian
argument treats the case of a single multiple point.
\end{abstract}

\section{Introduction}\label{sec:intro}

Numerical polarizations give projective compactified Jacobians. More general
stability conditions assign an integer to each connected cut of a curve. The
question is whether projectivity forces all these integers to be the ceilings of
one additive function. Even when the associated moduli space
identifies many sheaves, we recover the prescribed integers, including the cuts on
which that function must be integral.

\paragraph{Curves and sides.}
Throughout the paper $k$ is an algebraically closed field of arbitrary
characteristic. A curve is a connected reduced projective $k$-scheme of pure
dimension one. Fix a curve $X$ and let $V$ index its irreducible components $X_i$.
We identify a subset $A\subseteq V$ with the reduced subcurve $X_A=\bigcup_{i\in
A} X_i$. Unions, differences and complements of subcurves refer to their sets of
components. In particular, $A^c=V\setminus A$. The \emph{sides} are
\[
 \side(X)=\{A\subseteq V:\ \varnothing\ne A\subsetneq V,\ X_A\text{ and }X_{A^c}\text{ are connected}\}.
\]
For a finite set $S$ we denote its cardinality by $|S|$. For any vector $v$
indexed by a finite set $S$, write $v(A)=\sum_{i\in A}v_i$ for
$A\subseteq S$. We write $s(i)=s(\{i\})$ whenever the singleton is in the domain of $s$.

\paragraph{Stability.}
Fix $\chi\in\ZZ$. Following \cite[Definition~4.1]{F}, a stability condition of
vine type, or $V$-stability condition, of characteristic $\chi$ is a function
$s:\side(X)\to\ZZ$ subject to two axioms. Define
\[
   \delta(A)=s(A)+s(A^c)-\chi,\qquad \lo(A)=s(A)-\delta(A).
\]
We require $\delta(A)\in\{0,1\}$ for each side $A$. We call $\delta$ the defect of
$s$ and write $\delta_s$ when necessary. Thus $\lo(A)=\chi-s(A^c)$. A side is
\emph{degenerate} if $\delta(A)=0$,
and $s$ is \emph{general} if there are no degenerate sides. For each partition
$V=A\sqcup B\sqcup C$ into sides, put $h=s(A)+s(B)+s(C)-\chi$. The second axiom is
\begin{equation}\label{eq:three}
 (\delta(A)+\delta(B)+\delta(C),h)\in\{(3,1),(3,2),(2,1),(0,0)\}.
\end{equation}
A \emph{general refinement} of $s$ is a general condition $s^+$ of the same
characteristic with $s^+(A)\ge s(A)$ for all sides. We construct one in
\sect{finite}.

For a coherent sheaf $F$ on a projective curve or subcurve $Z$ put $h^j(F)=\dim_k
H^j(Z,F)$ and $\chi(F)=h^0(F)-h^1(F)$. We say that a coherent sheaf $I$ on $X$ is
rank one and torsion-free if its stalk $I_{\eta_i}$ at each generic point $\eta_i$
is a one-dimensional $k(X_i)$-space and it has no nonzero subsheaf supported on
finitely many points. With $\iota_i:\Spec k(X_i)\to X$ the generic point map, put
\[
 I_A=\im\!\left(I\longrightarrow\bigoplus_{i\in A}(\iota_i)_* I_{\eta_i}\right).
\]
This is restriction modulo torsion, viewed on $X_A$ or pushed forward by its
closed immersion into $X$. A rank-one torsion-free sheaf $I$ is \emph{$s$-semistable} if
\[
             \chi(I)=\chi,\qquad \chi(I_A)\ge s(A)\quad(A\in\side(X)).
\]
Write $\Jcal_X(s)$ for the stack whose objects over a $k$-scheme $T$ are finitely
presented sheaves on $X\times T$, flat over $T$, with $s$-semistable geometric
fibers. Here we extend the component labels to geometric field extensions. Write
$\xi_s:\Jcal_X(s)\to J_X(s)$ for its good moduli space morphism. Thus $(\xi_s)_*$
is exact on quasi-coherent sheaves and the natural map
$\OO_{J_X(s)}\to(\xi_s)_*\OO_{\Jcal_X(s)}$ is an isomorphism. The space $J_X(s)$
is proper and is a scheme in this fixed-curve setting \cite[Definition~5.1,
Theorems~6.6 and 7.4]{F}. For general $s$ we call it a fine compactified Jacobian.

A \emph{numerical polarization} is a vector $q\in\RR^V$ of sum $\chi$. It induces
the thresholds $\lceil q(A)\rceil$ on sides \cite[Lemma-Definition~4.9]{F}. We
call the resulting condition \emph{classical}. Complementarity shows that inducing
$s$ is equivalent to
\begin{equation}\label{eq:target}
\begin{cases}
 q(A)=s(A) &\text{if }\delta(A)=0,\\
 s(A)-1<q(A)<s(A) &\text{if }\delta(A)=1
\end{cases}
\qquad(A\in\side(X)).
\end{equation}
Indeed, rounding a number and its complement up adds one to their integral total
precisely when they are nonintegral.

\begin{theorem}[Fixed-curve criterion]\label{thm:main}
Let $X$ be a connected reduced projective curve over an algebraically closed
field, and let $s$ be any $V$-stability condition of characteristic $\chi\in\ZZ$
on $X$. The good moduli space $J_X(s)$ is projective if and only if there is a
vector $q\in\mathbb Q^V$ with $q(V)=\chi$ and
\[
               s(A)=\lceil q(A)\rceil\quad\text{for every }A\in\side(X).
\]
\end{theorem}

The sufficient direction is \cite[Corollary~7.2]{F}. Rational weights suffice
because a consistent system of rational linear equations has a rational point and
a rational basis of directions. Rational points are therefore dense in the affine
space cut out by the equalities, and the remaining inequalities are strict. We
prove necessity below, concluding in \sect{assembly}.

\paragraph{A finite test on nodal curves.}
A nodal curve has only ordinary nodes as singularities, with completed local ring
$k[[x,y]]/(xy)$. For a nodal curve $C$ the dual
graph $\Gamma=(V,E)$ has one vertex per component and one edge per node, joining
the two components containing its branches. Loops and parallel edges are allowed.
A \emph{spanning unicycle} $H$ is a connected spanning subgraph with $|E(H)|=|V|$.
It has a unique cycle. For $A\subseteq V$ let $H[A]$ be the induced subgraph,
counting a loop once at its vertex. Put
\[
   \chi_{H,a}(A)=a(A)-|E(H[A])|\qquad(a\in\ZZ^V).
\]
Fix a general refinement $s^+$. The allowed labels on $H$ are the elements of
\begin{equation}\label{eq:labels}
 \Lab_H(s^+)=
 \left\{a\in\ZZ^V:
 \begin{aligned}
 &a(V)=\chi+|E(H)|,\\
 &\chi_{H,a}(A)\ge s^+(A)\quad(A\in\side(C))
 \end{aligned}\right\}.
\end{equation}
The same notation will apply to any connected spanning subgraph.

For each spanning unicycle $H$ and each $a\in\Lab_H(s^+)$ choose line bundles of
Euler characteristic $a_i$ on the
normalized components. At nodes outside $H$ leave the two branches independent.
Glue along a spanning tree of $H$ with fixed isomorphisms of fibers, and vary the
remaining gluing by $z\in\GG_m=\Spec k[z,z^{-1}]$. The resulting sheaves give a
morphism to $J_C(s)$, extending uniquely by properness to
\[
                 g_{H,a}:\PP^1\longrightarrow J_C(s).
\]
Sections~\ref{sec:labels} and~\ref{sec:nodal} justify this construction,
finiteness of the list and independence of the degrees from the choices. Let $\T$
be the set of pairs $(H,a)$ for which $g_{H,a}$ is nonconstant. For a line bundle
$P$ on $J_C(s)$ write $\ell_{H,a}(P)=\deg g_{H,a}^*P$. We use the convention
$\deg_Z N=\chi(N)-\chi(\OO_Z)$ for a line bundle $N$ on a proper curve $Z$. By an
effective one-cycle
we mean a finite sum of integral curves with nonnegative integral coefficients. We
call it numerically trivial if it pairs to zero with every line bundle, using the
degrees on the normalizations of the curves.

\begin{theorem}[Gluing curves]\label{thm:test}
Let $C$ be a nodal curve, $s$ a $V$-stability condition on $C$, and $s^+$ any
general refinement. Then $J_C(s)$ is projective if and only if some line bundle
$P$ on it satisfies
\[
                  \ell_{H,a}(P)>0\qquad((H,a)\in\T).
\]
If it is not projective, there are integers $m_{H,a}\ge0$, not all zero, such that
\[
          \sum_{(H,a)\in\T}m_{H,a}\,(g_{H,a})_*[\PP^1]
\]
is a nonzero numerically trivial effective one-cycle.
\end{theorem}
The test is vacuous for a tree. The line bundle in the test need not be ample on
the whole space. Its degrees determine a polarization after a choice on the
bridges. We prove this in \sect{nodal}, including a denominator bound and
independence from the refinement.

\paragraph{Six labeled components.}
The simple adjacency graph on the components of a curve joins two distinct
vertices precisely when the corresponding components meet. Suppose this graph is
the complete graph $K_6$, with $V=\{1,\ldots,6\}$. Every nonempty proper subset is
a side. We write $ij6$ for $\{i,j,6\}$ and similarly for other triples.

Take $\chi=2$ and set $s(A)=\lceil |A|/3\rceil$ for $|A|\ne3$. In each of the ten
complementary pairs of triples give one member threshold two and the other
threshold one. Encode the choices by a simple graph $G_s$ on $\{1,\ldots,5\}$,
declaring $ij$ an edge if $s(ij6)=2$. Recall that a graph is a \emph{threshold
graph} if there are real numbers $r_i$ with $r_i+r_j>0$ on edges and $r_i+r_j<0$
on nonedges, for distinct vertices $i,j$. This is equivalent to the usual
convention with a single cutoff \cite[Section~1]{GWZ}, by moving the cutoff
slightly if necessary and subtracting half of it from each weight.

\begin{cor}[Six components]\label{cor:example}
For every curve with simple adjacency graph $K_6$, the $2^{10}$ choices above are
general $V$-stability conditions. The space $J_X(s)$ is projective exactly when
$G_s$ is a threshold graph. Of the $1024$ choices, $332$ give a projective
compactified Jacobian and $692$ give a nonprojective one. If $X$ is nodal with
dual graph $K_6$, in every nonprojective case there are four distinct rational
gluing curves whose sum is numerically trivial.
\end{cor}
We count conditions on labeled components, without asserting pairwise
nonisomorphism of the spaces. For example, prescribe threshold two on
\[
                         135,\quad 245,\quad 236,\quad 146 .
\]
These triples occur in the obstruction on a different graph in
\cite[Example~1.6]{V}. Each index occurs twice. Thus a polarization inducing these
thresholds would give $4<2q(V)=4$ by summing its four strict lower bounds. This
already accounts for $2^6$ nonprojective choices. We prove the full count and
construct the four curves at the end of \sect{nodal}.

\paragraph{Prior work and proof strategy.}
Viviani asked about projectivity for fine compactified Jacobians of vine type on
nodal curves \cite[p.~7, question~(4)]{V}. Fava, Pagani and Viviani asked about
local projectivity over a general base \cite[Question~7.3]{F}. Their schematicity
theorem \cite[Theorem~7.4]{F} applies over our field. Corollary~\ref{cor:example}
shows that the projectivity question already has a negative answer over a point.

Viviani's universal theorem \cite[Theorem~4.1]{P} determines relative projectivity
over the moduli stack of stable pointed curves. Its proof uses the relative Picard
group over that stack. The introduction asks whether a nonclassical condition can
yield a relatively projective moduli space, explicitly including the case of a fixed
curve \cite[p.~5]{P}. Relative nonprojectivity alone does not identify a
nonprojective fiber. By Theorem~\ref{thm:main}, on a fixed curve every
nonclassical $s$ gives a nonprojective compactified Jacobian. Choosing
polarizations compatibly as the curve varies is
a separate problem.

The main step is a numerical reconstruction. A general refinement of $s$ gives a
fine space mapping to $J_X(s)$. On a nodal curve, a spanning tree of the dual
graph fixes the discrete data of a sheaf, and adding one cycle supplies a gluing
parameter. We use Viviani's count of the admissible data \cite[Theorem~1.26]{V}.
We then show that degrees along the completed gluing curves fit together to give
one vector of weights. A degree can vanish after passage to the coarser space. The
surviving curves, together with independent choices at bridges, give exactly the
equalities and strict inequalities in \eqr{target}.

For more general singularities, we separate branches and insert trees of rational
curves. Finiteness allows us to pull an ample bundle back to each such expansion.
The same side can be represented on different expansions. A specialization formula
and a four-point calculation make the weights independent of these choices. The
case of a single multiple point requires a different argument since its incidence
graph has no cycles. There the character of a linearized bundle on a Grassmannian
supplies the polarization.

\section{Refinements and finite modifications}\label{sec:finite}
\paragraph{Two rounding inequalities.}
For sides with disjoint vertex sets $A,B$ with $U=A\cup B$ also a side, set
$C=U^c$. With $h$ as in \eqr{three}, the two errors are
\begin{align*}
 s(A)+s(B)-s(U)&=h-\delta(C),\\
 \lo(U)-\lo(A)-\lo(B)&=\delta(A)+\delta(B)-h.
\end{align*}
Both belong to $\{0,1\}$ by \eqr{three}. If $U$ is degenerate, equality to zero in
either line forces both $A$ and $B$ to be degenerate. We will apply this
observation repeatedly, including in reverse order along a sequence of unions.

To construct a general refinement, choose a root component and increase $s(A)$ by
one exactly on the degenerate sides
avoiding the root. This increases one threshold in each degenerate complementary
pair. In \eqr{three} a partition with one degenerate part gains zero or one, and a
partition with three gains two. Thus this procedure gives a general refinement.
For any such refinement, $s^+(A)=s(A)$ whenever $\delta(A)=1$, by complementarity.

\paragraph{Closed points.}
For a semistable sheaf $I$, call a side $A$ tight if $\chi(I_A)=s(A)$. A
semistable sheaf is stable if no
degenerate side is tight. It is polystable if for every tight degenerate side $A$
the restriction map $I\to I_A\oplus I_{A^c}$ is an isomorphism. Here and below
$I_{A^c}$ denotes the torsion-free quotient, whereas the kernel $K_A(I):=\ker(I\to
I_A)$ is a subsheaf supported on $A^c$. A tight degenerate side gives an
isotrivial specialization
\[
                      I\rightsquigarrow I_A\oplus K_A(I).
\]
The right side is semistable. Its second summand can differ from $I_{A^c}$ by a
modification at the cut. These assertions follow from \cite[Proposition~3.10,
Definition~5.1 and Lemma~5.13]{F}. Each semistable sheaf has a unique polystable
specialization up to isomorphism and two sheaves define the same point precisely
when these representatives agree \cite[Propositions~5.12 and 6.17]{F}. This is the
equivalence relation we use throughout.

For a general condition the stack is a $\GG_m$-gerbe over the fine space, with
$\GG_m$ the multiplicative group acting by scalars \cite[Corollary~6.18]{F}. In
particular we may work with families locally and remove scalar ambiguity by
framing at a smooth point. The inclusion of semistable stacks for $s^+\ge s$ gives
a map
\[
                       J_X(s^+)\longrightarrow J_X(s).
\]
Here and below maps to spaces descend by the universal property for locally
Noetherian stacks \cite[Theorem~6.6]{Al}. See also \cite[Remark~6.5]{F}.

\begin{lemma}[Finite modification]\label{lem:finite}
Let $\nu:X'\to X$ be finite birational with $X'$ connected and reduced, inducing a
bijection on components. Restrict $s$ to the sides upstairs, which are sides
downstairs. Then pushforward induces a finite map $J_{X'}(s|_{X'})\to J_X(s)$.
\end{lemma}
\begin{proof}
The side axioms upstairs are a subset of those downstairs, since connected sets
map to connected sets.

Restriction modulo torsion is the image in the sum of the relevant generic stalks.
This description commutes with finite pushforward, which preserves Euler
characteristics. For a side $A$ downstairs let $A_j$ be its connected pieces
upstairs. Each touches $A^c$ upstairs by connectedness. Downstairs all the other
pieces thus meet the connected set $A^c$, so each $A_j$ is a side. Fix $j$, and
let $Z_\alpha$ be the connected pieces of the complement of $A_j$ upstairs. They are sides
upstairs since each touches $A_j$. For semistable $I$ upstairs,
\begin{gather*}
 \chi(I_{A_j})\ge\chi-\sum_\alpha\lo(Z_\alpha)\ge s(A_j),
 \\
 \chi((\nu_*I)_A)=\sum_j\chi(I_{A_j})\ge\sum_j s(A_j)\ge s(A).
\end{gather*}
In fact $K_{A_j}(I)=\bigoplus_\alpha K_{Z_\alpha^c}(I)$ since the complementary
components upstairs are disjoint, and
\[
 \chi(K_{Z_\alpha^c}(I))=\chi-\chi(I_{Z_\alpha^c})
             \le\chi-s(Z_\alpha^c)=\lo(Z_\alpha).
\]
Downstairs merge the $Z_\alpha$ in connected order. Each partial union has
connected complement via $A_j$, so superadditivity of $\lo$ applies at every step.
Similarly merge the $A_j$ using the connectivity of $A^c$ and subadditivity of
$s$. This proves both bounds.

If $A$ is degenerate and tight for $\nu_* I$, equality holds throughout. The
equality rule applied backwards makes every $A_j$ and every $Z_\alpha$ degenerate,
with each $Z_\alpha^c$ tight. If $I$ is polystable the projections to the generic
factors indexed by each $Z_\alpha$ preserve $I$. Their sum and its complementary
projection therefore preserve $I$ as well. This gives the projection to $A_j$, and
summing over $j$ gives splitting across $A$ after pushforward.

Finite pushforward preserves flatness over the parameter space and commutes with
base change. It is injective on isomorphism classes here. An $\OO_X$-linear
homomorphism of pushforwards commutes with the finite algebra generically, hence
everywhere since the target is torsion-free. The induced map on good moduli spaces
is thus injective on geometric points by polystability. Properness and
quasi-finiteness give finiteness.
\end{proof}

\paragraph{A model with smooth branches.}
In the normalization algebra impose equality of residues at one retained branch
per incident component at each intersection point. Leave other branches separate.
This finite algebra contains $\OO_X$. The new curve has smooth components and the
same adjacencies. Its multiple points have completed rings of branch power series
with common constant term. Pullback by the finite map in \lem{finite} preserves
ampleness. Since the sides are unchanged, it will suffice to prove necessity for
this model.

In particular, at a point with $m$ retained branches and branch parameters $z_j$
the completed local ring is
\[
 \left\{(f_j)_{j=1}^m\in\prod_{j=1}^m k[[z_j]]: f_1(0)=\cdots=f_m(0)\right\}.
\]
This construction also separates all self-intersections. We first study nodal
curves independently, allowing self-nodes.

\section{Trees and cycles on a nodal curve}\label{sec:labels}
\paragraph{Graph and sheaf conventions.}
Let $C$ be a nodal curve as in \sect{intro}. For a spanning subgraph $H$ of
$\Gamma$ and disjoint sets of vertices $A,B$, write $E_H(A,B)$ for its edges with
one end in each set. Let $\partial_H A=E_H(A,A^c)$ and use $E(A,B)$ for
$E_\Gamma(A,B)$. A side of $H$ is a nonempty proper vertex set for which both
induced subgraphs are connected. Sides of $\Gamma$ correspond to sides of $C$. A
bridge of a connected graph is an edge whose removal disconnects it. A spanning
tree is a connected acyclic spanning subgraph. For connected $H$ write
\[
 b_1(H)=|E(H)|-|V|+1,\qquad
 \tau(H)=\#\{T:T\text{ is a spanning tree of }H\}.
\]
We allow a loop or a pair of parallel edges as a cycle of length one or two,
respectively. Put $C_H$ for the partial normalization separating the nodes outside
$H$, with finite map $\nu_H:C_H\to C$. Its dual graph is $H$. We identify its vertex set with $V$.

Fix $s$ on $C$ and a general refinement $s^+$. Write $\widetilde C_i$ for the
normalization of component $i$. At a node, a rank-one torsion-free sheaf either
identifies the two branch fibers or leaves them independent. Indeed, inside the
sum of its normalized bundles the module contains the conductor times that sum,
because it generates the sum over the normalization. Its space of values projects
onto both branch lines, and hence is either a graph of an isomorphism or the whole
sum.

Now let $I$ be a rank-one torsion-free sheaf of Euler characteristic $\chi$. Let
$H$ contain all vertices and precisely the edges at which $I$ is locally free. On
the
complete normalization let $N_v$ be the branch line bundles obtained from $I$
modulo torsion. Use the integers $a_v=\chi(N_v)$ as labels. An invertible sheaf on
a curve will also be called a line bundle. At a nonfree node one
takes the direct sum of the two branch modules and at a free node one glues.
Consequently
\begin{equation}\label{eq:euler}
   a(V)=\chi+|E(H)|,\qquad
   \chi(I_Y)=a(Y)-|E(H[Y])|.
\end{equation}
We call $H$ the free graph and $(H,a)$ the type of $I$. For $s^+$-semistability
the free graph must be connected, since different connected components would give
independent scalars. Conversely, every $a\in\Lab_H(s^+)$ is realized. Choose
bundles of degrees $a_i+g_i-1$ on $\widetilde C_i$ of genus $g_i$, possible by
using multiples of smooth points, and glue along $H$. Their pushforward under
$\nu_H$ has the required type and is semistable by \eqr{euler}. In particular
\eqr{labels} describes exactly the labels we need.

\begin{lemma}[Admissible labels]\label{lem:count}
For each connected spanning $H$ the number of allowed labels is $\tau(H)$, the
number of spanning trees of $H$. Restoring one missing edge and increasing the
label at either endpoint by one preserves admissibility.
\end{lemma}
\begin{proof}
We apply \cite[Definitions~1.3, 1.4, 1.9 and Theorem~1.26(2)]{V} in degree
$d=\chi-\chi(\OO_C)$. Our labels are the degree coordinates shifted by $1-g_v$ at
each vertex, where $g_v$ is the genus of the normalized component. In fact with
$D_v=\deg N_v$ and $S=E\sm E(H)$, writing $p_a(Y)=1-\chi(\OO_Y)$,
one has
\[
  a(Y)-|E(H[Y])|=D(Y)+|S\cap E(\Gamma[Y])|+1-p_a(Y).
\]
Use degree thresholds $n_Y=s^+(Y)-\chi(\OO_Y)$. For subcurves $A,B$ without a
common component the identity
\[
 \chi(\OO_{A\cup B})=\chi(\OO_A)+\chi(\OO_B)-|E(A,B)|
\]
counts the nodes between the two parts. Thus complementarity for $s^+$ gives
$n_Y+n_{Y^c}=d+1-|E(Y,Y^c)|$, and the rounding inequality gives $n_{A\cup
B}-n_A-n_B-|E(A,B)|\in\{-1,0\}$ whenever the three sets are sides. This verifies
the hypotheses on $n$. Also $D(V)=d-|S|$. The cited count now gives $\tau(H)$.
Restoring a missing edge and adding one to the label of either endpoint preserves
admissibility, also directly by \eqr{euler}.
\end{proof}

Each tree $T$ therefore has one label $a_T$. If a side $Y$ is crossed just once by $T$, then
\begin{equation}\label{eq:cut}
                     a_T(Y)-|E(T[Y])|=s^+(Y).
\end{equation}
Indeed, adding the two inequalities gives equality since both sums equal $\chi+1$.
This observation applies to every side by taking trees on the two connected parts
and adding one crossing edge.

\paragraph{Simultaneous tests on a cycle.}
Pagani and Tommasi show that a fine stability assignment in cycle rank one comes
from a numerical polarization \cite[Example~8.9]{PT}. Here we need simultaneous
control of integral walls and both adjacent values at a given strict cut.

Fix a spanning unicycle $H$ and partially normalize the nodes outside $H$. The
sides on $C_H$ are the sides of bridges and the proper nonempty arcs of the cycle
with all their attached trees. We call the latter \emph{full arcs}. The
description follows by considering whether the cut separates two vertices of the
cycle. In that case both parts must meet the cycle in connected segments, and no
attached tree can be cut.

\begin{lemma}[Rounding on a unicycle]\label{lem:round}
There are allowed labels on $H$ satisfying $\chi(I_A)=s(A)+1$ simultaneously on
all degenerate full arcs. For any prescribed nondegenerate full arc $A$, both
values $s(A)$ and $s(A)+1$ occur among these labels.
\end{lemma}
\begin{proof}
By \lem{finite} we may construct line bundles on the partial normalization, using
the restricted thresholds.

Write $\one_P$ for the indicator of a statement $P$. Number the cycle edges
$0,\ldots,m-1$ in order. The group $G_i$ consists of the vertex after edge $i$
together with all the trees attached to it. Index $G_i$ by $0\le i<m$. Let $[i,j)$
be the union from $G_i$ up to but excluding $G_j$, cyclically. For $0\le i,j<m$
put
\[
      a_{ij}=s([i,j))-\chi\,\one_{j<i}\ (i\ne j),\quad
      a_{ii}=0,\quad b_{ij}=a_{0i}+a_{ij}-a_{0j}.
\]
Then $a_{ij}+a_{ji}=\delta([i,j))$ for distinct indices, and $0\le
a_{ij}+a_{jk}-a_{ik}\le1$. For three distinct indices in cyclic order the latter
expression is the three-side sum minus $\chi$ minus $\delta([i,k))$. Apply
\eqr{three}. Reversing the order replaces the cyclic sum of the $a$'s by the sum
of the three $\delta$'s minus that cyclic sum, giving the same possibilities.
Repeated indices are immediate.

Thus $b_{ij}\in\{0,1\}$, $b_{ij}+b_{ji}=\delta([i,j))$ for distinct indices, and
$b_{ij}=0$ defines a total preorder by the triangle inequality. Since $b_{0i}=0$
for all $i$, take $r_i\in[0,1)$ representing this preorder, so $b_{ij}=0$ if and
only if $r_i\le r_j$, and $r_0=0$. Put $Q_i=a_{0i}-r_i$ and $Q_m=\chi$. The
differences $Q_{i+1}-Q_i$, $0\le i<m$, realize \eqr{target} on all arcs
since
\[
         s([i,j))-(Q_j-Q_i+\chi\one_{j<i})=b_{ij}+r_j-r_i .
\]
\paragraph{Integral tests.}
Choose $0<t<1$ with $Q_i+t\notin\ZZ$ for every $i$. Let $I^{\rm cut}$ denote the
bundle before regluing the cycle edges and
prescribe on the resulting tree groups
\[
 \chi(I^{\rm cut}_{G_i})=1+d_i,\qquad
 d_i=\lfloor Q_{i+1}+t\rfloor-\lfloor Q_i+t\rfloor .
\]
The total is $\chi$ after gluing the cycle. For an arc $A$ put
$d(A)=\sum_{G_i\subseteq A}d_i$. Then $\chi(I_A)=1+d(A)$. On degenerate arcs this
is always $s(A)+1$. On each nondegenerate arc it assumes both $s(A)$ and $s(A)+1$
as $t$ varies. Indeed the telescoping sum on a wrapped arc has the additional
integer $\chi$. Translating both endpoints by $t$ gives the two adjacent integers
on disjoint open intervals whenever their fractional parts differ. No
single $t$ needs to achieve the lower value on all arcs at once. This includes
cycles of length two, and for a loop the single group before regluing has Euler
characteristic $\chi+1$ with no arc constraint.

Prescribe $s^+$ on the side of every bridge away from the cycle. For a rooted
subtree with root $v$ and children $w$, its Euler characteristic is
$a_v+\sum_w(\chi(I_{\text{subtree at }w})-1)$. These subtree totals determine the
normalized vertex Euler characteristics recursively from the leaves inward using
the group totals. Complementary bridge inequalities are equalities because the two
restrictions add to $\chi+1$. Hence the resulting bundles satisfy every
$s^+$-inequality. The same is true after pushforward by \lem{finite}.
\end{proof}

\section{Recovering the polarization from gluing degrees}\label{sec:nodal}

We convert degrees on gluing curves into a single additive function on vertices.
First we work with arbitrary line bundles, retaining the
signs of their degrees. A tiling and a balancing relation imply a period formula.
Positivity enters only when we use these periods to locate the weights between the
required integers.

\paragraph{A periodic tiling of the cycle space.}
For a numerical polarization the projection of cubes is part of the Namikawa
decomposition, as in \cite[Proposition~5.7 and (5.2.1)]{CPS}. Crepeau obtains
classical conditions from regular subdivisions of a Lawrence polytope
\cite[Corollary~4.20]{Cr}. Here we start with arbitrary general thresholds and
prove the tiling property directly, before using positivity.

Orient each edge and use the same symbol $e$ for the corresponding standard basis
vector of $\RR^E$. Write $t(e),h(e)$ for the tail and head vertices, and
$t_e=\varepsilon_{t(e)}, h_e=\varepsilon_{h(e)}$ for their standard basis vectors
in $\ZZ^V$. The boundary map $\partial:\RR^E\to\RR^V$ sends $e$ to $h_e-t_e$. With
the standard inner product set
\[
 W=\ker\partial,\qquad\Lambda=W\cap\ZZ^E,\qquad b=\dim W=b_1(\Gamma),
 \qquad \rho:\RR^E\longrightarrow W
\]
where $\rho$ is orthogonal projection. For any connected spanning subgraph $H$ we
regard $H_1(H,\ZZ)$ as the
subgroup of $\Lambda$ supported on $E(H)$, and write
$H^1(H,\ZZ)=\operatorname{Hom}(H_1(H,\ZZ),\ZZ)$. Real coefficients mean scalar
extension to $\RR$. The coedge of $e$ is the functional $c\mapsto
c_e=\langle\rho(e),c\rangle$.

Fix a reference vector $a_0\in\ZZ^V$ of sum $\chi+|E|$. Given a connected spanning
subgraph $H$ and $a\in\Lab_H(s^+)$, put $S=E\sm E(H)$. The lifts of $(H,a)$ are
the cubes
\begin{equation}\label{eq:cube}
 Q(x,S)=x+[0,1]^S,\qquad
 x\in\ZZ^E,\qquad a=a_0+\partial x-\sum_{e\in S}t_e .
\end{equation}
Here all nonlisted coordinates of the increment are zero. The right side of the
equation $\partial x=a-a_0+\sum_{e\in S}t_e$ has sum zero. Every difference of two
vertex basis vectors is the boundary of a path, so the solutions form one nonempty
$\Lambda$-coset. Fixing a varying coordinate at its lower or upper endpoint
restores the edge and adds its tail or head to $a$. Let $K$ consist of the tree
cubes and their faces. It is a locally finite cubical complex, periodic under
$\Lambda$. For a tree, $S=E\sm E(T)$, and the $\rho(e)$, $e\in
S$, form a basis of $W$ dual to the fundamental cycles of $T$. Indeed, for
$e\notin E(T)$ the unique signed cycle in $T+e$ with $e$-coordinate one is zero at
all other edges outside $T$. These cycles form an integral basis since a cycle
supported on a tree vanishes. In particular projection is injective on each cube.

\begin{lemma}[Projection]\label{lem:tiling}
The projection $\rho|_K:K\to W$ is a homeomorphism. Every facet is incident to
exactly two top-dimensional cubes. For each spanning unicycle its allowed labels
occur once each, modulo $\Lambda$, as facets of that type.
\end{lemma}
\begin{proof}
The case $b=0$ consists of one point. Suppose $b>0$.

\paragraph{Facets.}
A facet type has a connected unicyclic free graph $H$. Orient its unique cycle
cyclically and denote by $c\in\Lambda$ its signed cycle vector. Here $c_e$ is $1$
or $-1$ according to agreement of directions on the cycle and is zero off it. The
projected facet is perpendicular to $c$. Each cycle edge $e$ supplies one
incidence from each side via $T_e=H-e$. The labels on the facets adjacent to the
tree cubes extending in the positive $c$ direction are
\[
            a_{T_e}+t_e^{\rm cyc},
\]
where the endpoint here is the tail for the cyclic orientation. In fact if the
reference orientation is reversed this is the upper face in \eqr{cube}. For the
other direction the labels are $a_{T_e}+h_e^{\rm cyc}$.

For distinct cycle edges $e,f$, take the arc from the cyclic head of $f$ to the
cyclic tail of $e$, together with all attached branches. It is a side, crossed
once by each of $T_e,T_f$. Equation \eqr{cut} gives the same label sum for both
trees on this side, since their internal edges there agree. The added tails give
distinct sums, and likewise the heads. Thus by \lem{count} each list has $\tau(H)$
distinct labels and exhausts the allowed ones. For a loop the two lists each have
one entry. By \eqr{cube}, each lifted facet belongs to exactly one tree cube on
either side.

\paragraph{Multiplicity.}
The projected collection is locally finite by periodicity and finiteness modulo
$\Lambda$. Away from the walls count projected tree cubes with multiplicity. The
count is constant at generic points. A generic path crosses facets in their
relative interiors, where each departure is paired with one arrival. Coincident
facets contribute separately, and faces of codimension at least two can be
avoided.

There are $\tau(\Gamma)$ tree cubes modulo periods. The covolume of $\Lambda$ is
$\sqrt{\tau(\Gamma)}$. Indeed for a matrix of fundamental cycle columns the
nonzero maximal minors occur exactly on complements of trees and have absolute
value one. Restriction to those rows is an integral isomorphism by the fundamental
cycle basis, while for any other minor the omitted edges contain a cycle, giving a
nonzero kernel vector. Apply Cauchy--Binet. Each projected cube has volume
$1/\sqrt{\tau(\Gamma)}$ by duality. Thus the average multiplicity over a period is
exactly one.

Projection is proper by periodicity, so the image is closed. It contains the dense
set of generic points, hence is all of $W$. To check injectivity even on walls,
fix any preimage of a point. Consider just the cubes containing this preimage. In
a small ball about the image, their generic multiplicity is constant by the same
crossing argument, since all facets meeting the ball in this finite collection
contain the preimage and have their paired neighbor in the collection. This
multiplicity is positive. Two different preimages would give disjoint collections
of incident top cubes by injectivity on each cube, contradicting multiplicity one.
The claim follows.
\end{proof}
In what follows we identify each cube with its projection. The translation lattice
is $\Lambda$. The coedges $\rho(e)$ span the dual lattice with respect to the
Euclidean pairing.

\paragraph{Balancing degrees at a face.}
Let $L$ be any line bundle on $J_C(s^+)$. Fix a facet $F$ of type $(H,a)$ and
normalized component bundles with these Euler characteristics. In frames at the
branches, a free gluing has relation $f_{\rm tail}=u_e f_{\rm head}$ on the two
values, with $u_e\in k^\times$. The torus of parameters modulo changes by
component scalars is
\[
 \frac{(\GG_m)^{E(H)}}{\im\big((\GG_m)^V\longrightarrow(\GG_m)^{E(H)}\big)},
 \qquad (c_i)_{i\in V}\longmapsto
               (c_{t(e)}/c_{h(e)})_{e\in E(H)} .
\]
Fixing the values on a spanning tree to one leaves a copy of $\GG_m$. Its
coordinate, up to a constant or inversion, is the product of the $u_e$ around the
cycle, taking reciprocals on oppositely oriented edges. The compactified parameter
map $\tilde g_{H,a}:\PP^1\to J_C(s^+)$ exists by properness and is nonconstant
since distinct parameters give nonisomorphic stable sheaves. Its composite with
$J_C(s^+)\to J_C(s)$ is $g_{H,a}$. Put
\[
        \ell_F=\ell_{H,a}:=\deg\tilde g_{H,a}^*L\in\ZZ .
\]
For $L$ pulled back from $P$ on $J_C(s)$ this equals $\ell_{H,a}(P)$ in \sect{intro}.

The degree depends only on the type. In fact, differences of branch bundles of the
same multidegree can be lifted to a line bundle of multidegree zero on $C$ by
choosing gluings. Tensoring by this bundle carries one gluing family to the other
up to rescaling or inversion of the parameter, also on the completions by
separatedness. The action of the connected generalized Jacobian $\Pic^0(C)$ of
multidegree-zero line bundles preserves the degree of the pulled-back line bundle
by constancy in a connected family. In particular $\ell_F$ is periodic.

For adjacent top cubes $A,B$ separated by $F$, let $c_{AB}$ be the primitive cycle
of its unicyclic graph, with sign pointing from $A$ into $B$. Assign the jump
\[
                   j(A,B)=\ell_F c_{AB}\in W .
\]
\begin{lemma}[Balancing]\label{lem:balance}
The jumps $j(A,B)$ sum to zero in cyclic order around every codimension-two face.
\end{lemma}
\begin{proof}
Fix this face, of type $(H_2,a)$ with cycle rank $b_1(H_2)=|E(H_2)|-|V|+1=2$. In
the quotient by its direction space the incident cones form a complete fan in
$N_{\RR}$, where $N_\RR=N\otimes_\ZZ\RR$ and $N=H^1(H_2,\ZZ)$ is dual to
$H_1(H_2,\ZZ)$. Indeed, pair $W$ with the cycle subspace $H_1(H_2,\RR)\subset W$.
Under this map each $\rho(e)$ restricts to its coedge, the functional evaluating a
cycle at $e$. The $b-2$ projected edges outside $H_2$ are independent and span the
kernel. Each sector is generated by two signed coedges corresponding to deleting
two edges from $H_2$ to obtain a tree. They form an integral basis of $N$, so the
fan gives a smooth complete toric surface $Z$ by the fan construction
\cite[Chapters 1--2]{Fu}.

There is a morphism $Z\to J_C(s^+)$. Fix the normalized bundles of type $a$,
frames at the nodes, and no gluing outside $H_2$. Every two-dimensional cone
supplies an affine plane chart with the given basis as coordinate cocharacters. On
each chart set all tree gluings to one. For each of the other two edges, use the
equation $f_{\rm tail}=u f_{\rm head}$ on branch values if the incident cube
extends from the lower face, and the reverse equation at an upper face. At $u=0$
the indicated tail or head loses one point. These kernels are flat, since the
branch-value equations give a surjection to the sum of the node skyscraper
sheaves. The origin gives the assigned tree type by \eqr{cube}. Activating either
or both parameters restores edges, hence preserves stability. On the dense torus
the gluing scalars $f_{\rm tail}/f_{\rm head}$, modulo vertex scalings, have
cocharacter lattice $N$, since quotienting $\ZZ^{E(H_2)}$ by vertex differences is
the same as restricting integral functionals to cycles (use a spanning tree). The
sign is positive at a lower face, where the coordinate is $u_e$, and negative at
an upper face, where it is $u_e^{-1}$. The two chart parameters have cocharacters
the signed coedges of the sector, so every chart induces the same gluing map
there. Separatedness gives agreement on all overlaps.

Index the rays of this fan by $\sigma$. Each ray divisor $D_\sigma$ maps by the
compactified gluing parameter of the corresponding facet $F_\sigma$, with degree
one on the parameter. Indeed, on the open part of the divisor one gluing vanishes
in its chart, and the other coordinate is the sole remaining gluing off the tree,
up to inversion. Write $n_\sigma$ for the primitive ray generator. On a basis
chart a character of exponent $m$ is a Laurent monomial, of order $\langle
m,n_\sigma\rangle$ along $D_\sigma$. Intersecting the pullback of $L$ with
principal divisors of torus characters gives
$\sum_\sigma\ell_{F_\sigma}n_\sigma=0$. Choosing an oriented lattice area form on
$N$, the map $n\mapsto\det(n,-)$ sends the primitive rays to the primitive cycles
pointing across the walls in cyclic order. Thus the jumps sum to zero.
\end{proof}

\paragraph{Integration and periods.}
Fix a base cube and give it the vector zero. Summing jumps along a path of
adjacent top cubes gives vectors $p_A\in\Lambda$ satisfying $p_B-p_A=j(A,B)$.
Indeed the dual cell decomposition of the tiling is contractible, and
\lem{balance} checks the boundary of each dual two-cell. Equivalently, fill any
closed gallery by a disk in $W$ in general position with respect to the faces. The
only changes of the sum come from going around codimension-two faces and
backtracking. In dimension one the dual graph is a line. If $b=0$ there is just
one top cube, with $p_A=0$. Periodicity and connectedness give a homomorphism
$\Pi:\Lambda\to\Lambda$ with $p_{A+z}=p_A+\Pi(z)$.

\begin{lemma}[Coordinate periods]\label{lem:coord}
For each nonbridge $e$ there are integers $\beta_e,\lambda_e$ such that
\[
 \Pi(z)_e=\lambda_e z_e\quad(z\in\Lambda),\qquad
 p_{A,e}=\beta_e+\lambda_e x_e
       \quad\text{if }A=Q(x,S)\text{ and }e\in S.
\]
\end{lemma}
\begin{proof}
Let $e$ be a nonbridge. For $w\in W$ write $X(w)=(\rho|_K)^{-1}(w)$. Then $X(w)-w$
is bounded by periodicity. On a line $w+u\rho(e)$, the coordinate $X_e$ is
continuous and piecewise affine. Its derivative inside a top cube $Q(x,S)$ is $1$
when $e\in S$, and $0$ otherwise. This follows by inverting the basis projection
on that cube. The same monotonicity on a wall follows by continuity. Since
$\rho(e)_e=\|\rho(e)\|^2>0$, the coordinate tends to both infinities with $u$.

Each level $X_e=k+1/2$, $k\in\ZZ$, therefore meets every such line exactly once.
Indeed a face at a nonintegral value must have $e$ as a varying direction. There
the coordinate increases at unit speed on the line. Projection along $\rho(e)$
identifies this level with $\rho(e)^\perp$ in $W$, with continuous inverse by
strict crossing at the level. The top cubes meeting it are thus connected by facet
moves within the level, by joining generic points in the projected subdivision.
More explicitly, faces meeting the half-level cut it in their original
codimension, since their direction contains $\rho(e)$. After projection the cuts
are locally finite by continuity of the inverse. A generic path avoids all cuts of
codimension at least two. On each such facet $e$ is still missing, so the jump has
zero $e$-coordinate. Write $b_e(k)$ for their common value $p_{A,e}$.

Translation gives $b_e(j+z_e)-b_e(j)=\Pi(z)_e$ for all $j\in\ZZ$. A simple cycle
$z$ with $z_e=1$ exists since $e$ is a nonbridge. Thus $b_e(j)=\beta_e+\lambda_e
j$, with $\beta_e=b_e(0)$ and $\lambda_e=\Pi(z)_e$. This proves both identities
since the cube in the statement meets the level with $j=x_e$.
\end{proof}

Reversing the reference orientation of an edge $e$ reflects the lift in its
$e$-coordinate. By \eqr{cube},
$x_e$ goes to $-x_e-\one_{e\in S}$, and $p_{A,e}$ is negated if the same base cube
is used. Consequently $\beta_e$ goes to $\lambda_e-\beta_e$, and $\lambda_e$ is
unchanged. We may therefore orient individual cycles cyclically in the
calculations below.

We can now read off the periods from individual unicycles.
\begin{lemma}[Cycle period]\label{lem:period}
For a spanning unicycle $H$, the sum of the gluing
degrees over all its allowed labels equals $\lambda_e$ on every cycle edge $e$.
\end{lemma}
\begin{proof}
Fix a connected spanning unicyclic graph $H$ and orient its cycle. For
$\alpha\in\Lab_H(s^+)$ abbreviate $\ell_{H,\alpha}$ to $\ell_\alpha$. On each
oriented cycle edge $e$ mark the tree $T_e=H-e$. There is a
circular list alternating trees and labels. At $T_e$ the incoming label is
$a_{T_e}+t_e$ and the outgoing label $a_{T_e}+h_e$, using cyclic orientations.
Indeed project further to the cycle line, quotienting by the span of the coedges
outside $H$. The projected intervals have these endpoints by \eqr{cube}.

More explicitly, freeze all missing coordinates outside $H$ in the cube
description, keeping the same unit intervals in those directions for all adjacent
cubes. This is possible since the boundary on the connected graph $H$ surjects
onto the zero-sum integer vectors. The available lifts of any fixed tree then
differ by integral multiples of the cycle. Joining intervals by the two facet
lists in \lem{tiling} gives a disjoint union of circles modulo this translation,
since each tree has one incoming and one outgoing label. Each transition across
$T_e$ increases the cyclic coordinate $e$ by one, leaving the other cycle
coordinates fixed. Any closed list must therefore visit all edges equally often,
and each has just one tree modulo the period. Thus a simple closed list runs
through every tree exactly once and has displacement $c$. There is only one
circle. These are facet adjacencies in the full tiling. The total jump over the
list is $\Pi(c)$, so
\[
                  \lambda_H:=\sum_{\alpha\in\Lab_H(s^+)}\ell_\alpha=\lambda_e
                 \qquad(e\text{ on the cycle}).\qedhere
\]
\end{proof}

It follows that the $\lambda_e$ agree on every equivalence class of nonbridges for
the relation generated by lying on a common cycle. Indeed any cycle extends to a
spanning unicycle. We next compute a partial sum in the circular list. No sign
condition on $L$ has been used.

\begin{lemma}[Partial sum]\label{lem:partial}
Let $Y$ be a full arc in $H$. Orient the cycle so that $e$ enters $Y$ and $f$
leaves it. For a lift $A=Q(x,S)$ of the tree $T_f=H-f$, set
\[
              u_e(A)=\lambda_e x_e+\beta_e-p_{A,e}.
\]
Then
\begin{equation}\label{eq:partial}
 \sum_{\alpha\in\Lab_H(s^+)}
       \ell_\alpha\big(\chi_{H,\alpha}(Y)-1\big)
       =\lambda_H s^+(Y)-u_e(A).
\end{equation}
\end{lemma}
\begin{proof}
Start at the lift $A$ of $T_f$ and follow the list in the direction of $c$, the
cyclically oriented cycle vector. The incoming endpoint of $T_f$ is the lower face
and the outgoing endpoint is the upper face. The tail of $f$ lies in $Y$ and its
head lies outside. Since $f$ is not internal to $Y$, \eqr{cut} for the unique
crossing $e$ in $T_f$ gives
\[
\begin{array}{c|cc}
 & \text{incoming at } T_f & \text{outgoing at }T_f\\ \hline
 \alpha & a_{T_f}+t_f & a_{T_f}+h_f\\
 \chi_{H,\alpha}(Y) & s^+(Y)+1 & s^+(Y)
\end{array}
\]
At any other tree the value changes only if the removed edge crosses
the cut. Hence it is $s^+(Y)$ from the outgoing label of $T_f$ through the
incoming label of $T_e$, and $s^+(Y)+1$ on the rest of the list.

On this first interval the coordinate $x_e$ stays fixed up to the lower endpoint
of the lifted $T_e$. Each crossing adds $\ell_\alpha$ to the $e$-coordinate of
$p$, since the cycle has $e$-coordinate one. By \lem{coord} the final coordinate
is $\beta_e+\lambda_e x_e$. The sum on that interval is therefore $u_e(A)$.
Subtracting it from $\lambda_H s^+(Y)$ gives \eqr{partial}.
\end{proof}

\begin{lemma}[Surviving gluing curves]\label{lem:survive}
For an allowed label $\alpha$ of a spanning unicycle $H$, the map $g_{H,\alpha}$
is nonconstant if and only if
\[
     \chi_{H,\alpha}(A)=s(A)+1
             \quad\text{for every degenerate full arc }A\text{ of }H.
\]
In particular this condition is independent of the choice of normalized bundles.
\end{lemma}
\begin{proof}
Work on $C_H$ with the restricted conditions. A bundle $I$ with normalized Euler
characteristics $\alpha$ satisfies the upstairs inequalities by \eqr{euler}. By
\lem{finite} its parameter map is nonconstant after pushforward if and only if it
is nonconstant on the good moduli space of $C_H$.

For a degenerate full arc $A$, the two restrictions have Euler characteristics
summing to $\chi+2$. If $\chi(I_A)\ne s(A)+1$, one of the two restrictions is
tight for $s$. The specialization in \sect{finite} splits the two crossing edges.
The two resulting pieces are on trees and their normalized bundles, including the
twists at the cut, are fixed up to isomorphism. Thus the resulting class is
independent of the gluing parameter and $g_{H,\alpha}$ is constant.

Conversely, suppose $\chi(I_A)=s(A)+1$ on every degenerate full arc.
Split all degenerate bridges one after the other. Indeed, for an as yet unsplit
degenerate bridge the two Euler characteristics sum to $\chi+1$, so one side is
tight. Grading at it unglues that node and decreases the normalized bundle on the
other endpoint by one point. This preserves the Euler characteristic of every
restriction containing both endpoints or neither, hence of all full arcs and both
sides of every other bridge.

After these specializations every tight degenerate side is split. The result is
polystable by the splitting criterion and retains every cycle gluing. The loop
product still distinguishes isomorphism classes because the remaining component
scalars cancel around the cycle. Thus $g_{H,\alpha}$ is nonconstant. This also
works when all arcs are degenerate. For example, on a triangle with $\chi=0$ and
all thresholds zero, the line bundles with normalized Euler characteristics
$(1,1,1)$ have Euler characteristic one on every proper arc. They retain the
gluing modulus.
\end{proof}

\begin{prop}[Nodal reconstruction]\label{prop:nodal}
Suppose $P$ is a line bundle on $J_C(s)$ with $\ell_{H,\alpha}(P)>0$ for all
$(H,\alpha)\in\T$. For a bridge of $\Gamma$, prescribe the sum on either side $Y$
to be $s(Y)-\delta(Y)/2$. There is a unique polarization $q$ with these bridge
sums and with
\begin{equation}\label{eq:average}
 q(Y)=\frac{1}{\lambda_H}
       \sum_{\alpha\in\Lab_H(s^+)}
       \ell_{H,\alpha}(P)\big(\chi_{H,\alpha}(Y)-1\big)
\end{equation}
for every full arc $Y$ of every spanning unicycle $H$, where
$\lambda_H=\sum_{\alpha\in\Lab_H(s^+)}\ell_{H,\alpha}(P)>0$. It induces $s$ and is
independent of $s^+$. A common denominator for $q$ is
\[
                  M=\operatorname{lcm}\big(\{2\}\cup
                    \{\lambda_H:H\text{ a spanning unicycle of }\Gamma\}\big).
\]
If every bridge cut is degenerate, we may take the least common multiple of the
$\lambda_H$ alone, with $\operatorname{lcm}(\varnothing)=1$.
\end{prop}

\begin{proof}
Use the pullback of $P$ as $L$. By \lem{survive}, the degrees vanish on the
constant maps and are strictly positive on the rest. By \lem{round}, at least one
map survives on each unicycle. Every nonbridge occurs on such a cycle, so
\lem{period} gives $\lambda_e>0$ for every nonbridge.

For a bridge $e$ the lift has a constant integral coordinate $x_e$ since this edge
occurs in every spanning tree and $K$ is connected. Put $\lambda_e=1$. If $Y$ is
its head side, set
\[
 \eta_e=s^+(Y)-s(Y)+\delta(Y)/2,\qquad \beta_e=\eta_e-x_e.
\]
In particular the two possible head shares on a degenerate cut are zero and one.
Write $D=\operatorname{diag}(\lambda_e)_{e\in E}$ and $\beta=(\beta_e)_{e\in E}$.
Then $D$ preserves $W$ bijectively since it is invertible and agrees with $\Pi$ on
a spanning lattice. Define
\begin{equation}\label{eq:vector}
       q=a_0-\sum_{e\in E}t_e-\partial D^{-1}\beta .
\end{equation}
This has total $\chi$. For a lift $A=Q(x,S)$ of a tree $T$ put
$\theta=x+D^{-1}(\beta-p_A)$. By \lem{coord}, $\theta_e=0$ on $S$. Since $\partial
D^{-1}p_A=0$, equation \eqr{cube} gives
\begin{equation}\label{eq:shares}
 a_T=q+\sum_{e\in E(T)}
        \big((1-\theta_e)t_e+\theta_e h_e\big).
\end{equation}
On reversal of an edge the two shares are interchanged and \eqr{vector} stays
fixed by the reflection rule above. For a bridge this uses
$\eta_e\mapsto1-\eta_e$.

If $Y$ is crossed once by $T$, the internal edges each contribute one to
\eqr{shares} on $Y$. By \eqr{cut}, $s^+(Y)-q(Y)$ is the share of the crossing edge
inside $Y$. For a bridge this gives the prescribed value. For a full arc use $T_f$
as in \lem{partial}. Its head share at $e$ is $u_e(A)/\lambda_H$, giving~\eqr{average}.

Every side with at least two crossing edges is a full arc in a spanning unicycle,
obtained by taking trees on both parts and two crossing edges. On a degenerate arc
every label of positive weight has $\chi_{H,\alpha}(Y)-1=s(Y)$ by \lem{survive}. On a
nondegenerate arc the two possible values are $s(Y)-1,s(Y)$ and each has positive
weight by Lemmas~\ref{lem:round} and~\ref{lem:survive}. Their mean is strictly
between them. Thus \eqr{target} holds on every side.

These sums determine the weights. For a vertex $v$, every connected component $B$
of $\Gamma-v$ is a side, since all other components touch $v$. Consequently
\begin{equation}\label{eq:vertex}
           q_v=\chi-\sum_{B\in\pi_0(\Gamma-v)}q(B),
\end{equation}
where $\pi_0$ denotes the set of connected components. The empty sum is zero. Now
\eqr{average}, the bridge convention and \eqr{vertex} prove the denominator
assertion.

\emph{Independence of the refinement.}
Fix $H$ and compare two general refinements $r,r'$. Let $B_0(H)$ consist of those
bridges of $H$ whose cut is degenerate for $s$. These need not be bridges of
$\Gamma$. For $b\in B_0(H)$ let $x_b(r)$ be the endpoint on the side where $r$
exceeds $s$ by one. On surviving labels define
\[
 \alpha'=\alpha-\sum_{b\in B_0(H)}\varepsilon_{x_b(r)}
                  +\sum_{b\in B_0(H)}\varepsilon_{x_b(r')}.
\]
Each full arc and each side of a different bridge contain both endpoints of $b$ or
neither. Thus full-arc values are unchanged and the bridge equalities on $C_H$
become precisely those for $r'$. The degenerate arcs are centered and the
nondegenerate thresholds have not changed. By \lem{finite} this gives a label for
$r'$ on $C$, and interchanging $r,r'$ gives the inverse.

To compare the degrees, fix bundles of Euler characteristics
$\alpha-\sum_{b\in B_0(H)}\varepsilon_{x_b(r)}$ on the normalization. For each
refinement add back the corresponding bridge points and use the same gluings on
the remaining edges. Splitting the degenerate bridges as in \lem{survive} removes
precisely the points added back. Thus the maps to $J_C(s)$ agree on the gluing
torus, and hence on its completion. Their degrees coincide. The other labels have
degree zero. Equations~\eqr{average} and~\eqr{vertex} now prove the claim,
including positivity for the other refinement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:test}]
An ample line bundle has positive pullback degree on every nonconstant parameter.
Conversely, \prp{nodal} constructs a numerical polarization, so
\cite[Corollary~7.2]{F} gives projectivity. In particular this implication uses no
projectivity assumption on $J_C(s^+)$.

Suppose the test fails. Then $\T\ne\varnothing$. Write $g_j$ for the maps indexed
by $j\in\T$. In $\RR^\T$ choose a basis of the real span of the vectors
\[
                   (\deg g_j^*P)_{j\in\T},\qquad P\in\Pic(J_C(s)),
\]
consisting of such vectors. Use them as the rows of an integer matrix, and write
$c_j$ for its columns. If zero were outside the convex hull of the columns, a
point $w$ of that hull nearest to zero would satisfy
$\langle w,c_j\rangle\ge\|w\|^2>0$ for every $j$, by differentiating along the
segment to $c_j$. Approximate $w$ by a rational vector and clear denominators.
Taking the tensor product of the row bundles to the resulting integer powers would
pass the test.

Thus zero belongs to the convex hull. In a convex expression of minimal support
the participating columns are affinely independent, since an affine dependence
allows one coefficient to be reduced to zero. The coefficients are rational by
linear algebra. After clearing denominators we have $m_j\in\ZZ_{\ge0}$, not all
zero, with $\sum_jm_jc_j=0$. If the span has dimension zero we can simply take one
coefficient equal to one. For every line bundle $P$ the intersection with
$(g_j)_*[\PP^1]$ equals $\deg g_j^*P$, by the degree formula on the normalization
of the image including the full function-field degree. Each pushforward is a
nonzero effective cycle. The asserted sum is therefore nonzero as a cycle and has
zero numerical class.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:example}]
Every complementary pair has threshold sum three. The possible sizes of three
parts are $(1,1,4)$, $(1,2,3)$ and $(2,2,2)$, with threshold sums $4$, either $3$
or $4$, and $3$, respectively. Thus \eqr{three} holds and $s$ is general.

Write $q_i=1/3+x_i$ with $\sum_i x_i=0$. Set $r_i=x_i+x_6/2$ for $1\le i\le5$. Then
\[
             q(ij6)-1=r_i+r_j,\qquad
             x_6=\frac{2}{3}\sum_{i=1}^5r_i,\qquad
             x_i=r_i-\frac{x_6}{2}\quad(i\le5).
\]
A polarization inducing $s$ therefore gives a threshold representation of $G_s$.
Conversely, invert these formulas for a threshold representation, rescaling all
$r_i$ by one small positive factor so that $|x_i|<1/18$ for all six indices. For
$|A|\ne3$ the perturbation $x(A)$ has absolute value less than $1/3$, so the
ceilings do not change. For $|A|=3$ it has the required sign by construction and
complementation. By Theorem~\ref{thm:main} this proves the projectivity criterion.

\paragraph{Counting and locating an obstruction.}
We recall the argument behind the count of labeled threshold graphs
\cite[Table~1]{GWZ}. It will also locate the four curves. Consider four distinct
vertices $a,b,c,d$ such that $ab,cd$ are edges and $ac,bd$ are nonedges. In a
threshold representation, summing along the two edges and then along the two
nonedges would give opposite strict signs for the same sum. Conversely, in the
absence of this pattern the neighbor sets of any two vertices are comparable by
inclusion after removing those two vertices. Otherwise a witness on each side
gives the pattern. Write $N(v)$ for the neighbor set of $v$ and take $v$ of
maximum degree. If a nonneighbor $w\ne v$ had a neighbor $z$, comparability and
maximality would give $w\in N(z)\setminus\{v\}\subseteq N(v)\setminus\{z\}$, a
contradiction. Hence the graph has an isolated vertex or a vertex adjacent to
every other vertex. Remove such a vertex and proceed by induction, assigning a
sufficiently negative or positive weight when putting it back. This proves the
converse.

For $n\ge2$ the two possibilities are disjoint and exchanged by complementation.
Prescribing $j$ isolated vertices leaves an arbitrary threshold graph on the rest.
Thus inclusion--exclusion gives the numbers $h_n$ on $n$ labeled vertices as
\[
 h_0=h_1=1,\qquad
 h_n=2\sum_{j=1}^n(-1)^{j+1}\binom{n}{j}h_{n-j}\quad(n\ge2).
\]
We obtain $h_2=2$, $h_3=8$, $h_4=46$, $h_5=332$ and $2^{10}-h_5=692$.

In each nonprojective case choose a pattern as above. The four triples
\[
          \mathcal U=\{ab6,\ cd6,\ V\setminus ac6,\ V\setminus bd6\}
\]
all have threshold two, and every index occurs exactly twice among them.

\paragraph{Four curves.}
Now assume $X$ is nodal with dual graph $K_6$. Here $s=s^+$ and $L$ is an
arbitrary line bundle on $J_X(s)$. Any
two edges belong to a common triangle or quadrilateral. By \lem{period} all
$\lambda_e$ have the same value $\lambda$, which may be zero or negative. Define
\[
         R=\lambda\Big(a_0-\sum_{e\in E}t_e\Big)-\partial\beta .
\]
Then $R(V)=2\lambda$. For a tree lift $A=Q(x,S)$ set $u=\lambda x+\beta-p_A$. This
vector vanishes on $S$. Using $\partial p_A=0$ in \eqr{cube} gives
\[
       \lambda a_T=R+\sum_{e\in E(T)}\big((\lambda-u_e)t_e+u_e h_e\big).
\]
For a full arc $Y$ of any $H$ use the orientations and tree $T_f$ of
\lem{partial}. The share at the head of $e$ is $u_e$. Hence, without dividing by
$\lambda$,
\begin{equation}\label{eq:signed}
 R(Y)=\lambda s(Y)-u_e
    =\sum_{\alpha\in\Lab_H(s)}\ell_\alpha\big(\chi_{H,\alpha}(Y)-1\big).
\end{equation}
Reversing an edge changes the corresponding $\beta_e$ to $\lambda-\beta_e$, so $R$
is the same for all the orientations used here.

For each $Y\in\mathcal U$ relabel locally, writing $Y=\{a,b,c\}$ with $a<b<c$ and
$Y^c=\{d,e,f\}$ with $d<e<f$. With $ij$ denoting the edge between $i$ and $j$,
take
\[
       E(H_Y)=\{ab,ac,ad,ae,de,df\},\qquad
       \alpha^Y_i=1+2\one_{i=a}.
\]
This is a unicycle with triangle $ade$ and full arc $Y$. The label has sum eight
as required. If $a\in B$, then $\chi_{H_Y,\alpha^Y}(B)=2+|B|-|E(H_Y[B])|\ge2$.
Otherwise that value is the number of components of the induced forest. The only
connected triple avoiding $a$ is $def$, whose threshold is one. Every set of size
at least four avoiding $a$ has at least two connected components. Thus the label
is
allowed.

The leaf cuts force $\alpha_b=\alpha_c=1$ for every allowed label. Therefore
$\chi_{H_Y,\alpha}(Y)=\alpha_a$. Its possible values are two and three. In the
latter case all other entries must equal one, since each is at least one and the
sum is eight. Put $g_Y=g_{H_Y,\alpha^Y}$. Equation~\eqr{signed} gives
$R(Y)=\lambda+\deg g_Y^*L$. Summing over $\mathcal U$ now gives
\[
                  \sum_{Y\in\mathcal U}\deg g_Y^*L
                       =2R(V)-4\lambda=0 .
\]
The four maps are nonconstant by \lem{survive}. Their generic free graphs are
distinct, since $a$ is the unique vertex of degree four in $H_Y$ and its two leaf
neighbors are $b,c$. The image curves are rational. Indeed, over the function
field of an image curve, framing at a fixed smooth point of $X$ gives a
representative sheaf by \sect{finite}. The normalized bundles become the
chosen ones after pullback to $k(z)$, hence are already isomorphic to them over
the image field by base change for sections of their degree-zero ratios. In such
frames the product of the gluings recovers $z$ up to a fixed scalar and inversion.
Thus the field extension has degree one even in positive characteristic. Each
pushforward is the fundamental cycle of its image, proving the last assertion.
\end{proof}

\section{Finite maps from nodal expansions}\label{sec:expand}
\paragraph{Lifting the thresholds.}
Return to the model of \sect{finite} and again call it $X$. Write $\Sigma$ for the
set of multiple points, including nodes. The incidence graph $B_X$ is bipartite
with vertex set $V\sqcup\Sigma$ and edge set
\[
               \{(i,p)\in V\times\Sigma:p\in X_i\}.
\]
There are no edges between two original vertices in this graph. At each $p$ insert
a tree $E_p$ of smooth rational curves with one marked point per incidence. Attach
the original branches at these marks to form a nodal curve $Y$. Require marks to
be distinct smooth points and every end of the tree to carry an original
attachment. A single vertex is allowed. Write $E_{\rm
exc}=\bigcup_{p\in\Sigma}E_p$, identified also with its set of components, and
$\pi:Y\to X$ for the contraction, given by the
original maps on $X_i$ and the constant map to $p$ on $E_p$. The component maps
agree at the nodes and therefore glue.

For a set $D$ of vertices on $Y$ put $A=D\cap V$. We call $A$ its original part.
On sides use the following two conditions, with $s^+$ a fixed general refinement
on $X$,
\[
 (s_0(D),s_1(D))=
 \begin{cases}
 (0,1)&A=\varnothing,\\
 (\chi,\chi)&A=V,\\
 (s(A),s^+(A))&\varnothing\ne A\subsetneq V .
 \end{cases}
\]
Indeed a path projects to a chain of incident original components, so any nonempty
original part of a connected set is connected. If both parts are nonempty they are
sides downstairs. Complementarity follows from the formula. In a partition into
three sides, one empty original part gives a degenerate side for $s_0$ and a
complementary pair downstairs. Two empty original parts give three degenerate
sides for $s_0$. For $s_1$ either case gives threshold sum $\chi+2$. With no empty
part the axioms follow directly from those on $X$. Thus $s_1$ is a general
refinement of $s_0$. Both formulas commute with contraction of internal tree
edges.

\begin{prop}[Contraction]\label{prop:finite}
For a fixed nodal expansion $\pi:Y\to X$, pushforward takes $s_0$-semistable
sheaves to $s$-semistable sheaves and preserves polystability. It induces a finite
morphism
\[
                    J_Y(s_0)\longrightarrow J_X(s).
\]
For the relative assertion let $S$ be a quasi-separated locally Noetherian scheme
and $\mathcal Y\to S$ a flat family of nodal curves, projective locally on $S$,
with a proper $S$-morphism $\pi:\mathcal Y\to X\times S$ inducing such expansions
on geometric fibers. For $i\in\{0,1\}$ suppose the fiberwise lift $s_i$ is a
relative stability condition and denote its relative good moduli space by
$J_{\mathcal Y/S}(s_i)$. Then pushforward induces a morphism $J_{\mathcal
Y/S}(s_i)\to J_X(s)\times S$. Finiteness is asserted only for the fixed expansion
with $s_0$.
\end{prop}

We prove the proposition in three steps. First we control the sections supported
on the exceptional trees. Next we compute restrictions after contraction. Finally
we recover the gluing parameters up to finitely many choices.

\begin{lemma}[Exceptional subtrees]\label{lem:bounds}
Let $F$ be $s_0$-semistable. Call nodes at which $F$ is free active and the others
inactive, and write $n_D$ for the
number of active edges leaving a connected exceptional subtree $D$. Write
$Z_1,\dots,Z_m$ for the connected components of $Y\sm D$, and let all sums over
$j$ run from $1$ to $m$. Let $\delta_0$ be the defect of $s_0$ and put
$\lo_0=s_0-\delta_0$. Then
\begin{equation}\label{eq:bounds}
 0\ \le\ \chi-\sum_j\lo_0(Z_j)\ \le\ \chi(F_D)\
 \le\ n_D+\chi-\sum_j s_0(Z_j)\ \le\ n_D .
\end{equation}
If $F$ is polystable and $n_D>0$, both bounds $0<\chi(F_D)<n_D$ are strict.
\end{lemma}
\begin{proof}
Each $Z_j$ and its complement are connected. Apply the two side inequalities to
$Z_j,Z_j^c$ and sum, using \eqr{euler}. Indeed if $n_j$ counts the active edges
from $Z_j$ to $D$, then
\[
     \chi(F_D)=\chi-\sum_j(\chi(F_{Z_j})-n_j),\qquad
     s_0(Z_j)-n_j\le\chi(F_{Z_j})-n_j\le\lo_0(Z_j).
\]
For the outer inequalities, the nonempty original parts of the $Z_j$ meet at the
same $p$ with $D\subseteq E_p$. Along a path out of $D$ the first original meets
$E_p$. Thus any nonempty proper union of these images is a side. Merge
successively and use complementary sums at the last merger. Empty images
contribute zero and a sole nonempty image has both values $\chi$.

If $\chi(F_D)=0$ or $\chi(F_D)=n_D$, every $Z_j$ is degenerate. Indeed the last
complementary pair is degenerate and the equality rule of \sect{finite} applies in
reverse. Moreover all $Z_j^c$ are tight in the first case and all $Z_j$ in the
second. For polystable $F$ the resulting splittings force $n_D=0$.
\end{proof}
\begin{proof}[Proof of \prp{finite} on individual sheaves]
Separate the inactive internal nodes of $E_{\rm exc}$, obtaining a forest with
line bundle $M$ given by the restriction of $F$ modulo torsion on the separated
components. For any line bundle $N$ on a rational forest,
\[
        h^0(N)=\max_R\{\chi(N|_R)-\#\text{ edges from }R\text{ to }R^c\},
\]
where $R$ runs through unions of irreducible components of the forest, including
the empty set, and $R^c$ denotes its complement there. Only internal forest edges
are counted in this formula. Extension by zero gives the lower bound. For the
reverse, take the union of the supports of all sections. After twisting down its
boundary a general section is generically nonzero everywhere on this union, so the
remaining component degrees are nonnegative. Then $H^1$ vanishes by detaching one
leaf at a time, since evaluation at its attaching point is surjective.

Apply this to $M$. The expression being maximized is $\chi(M)-\chi(M|_{R^c})$, so
\eqr{bounds}, summed over the connected components of $R^c$, gives $H^1(M)=0$. A
second application, twisting down all active original attachments, gives no
sections by the upper bound of \eqr{bounds}. Thus $\pi_*F$ embeds into
$\bigoplus_{i\in V}M_i$, where $M_i=F_{X_i}$ on the original component, with
allowed values at each point the evaluation image on active legs and unconstrained
values on inactive legs. In particular the pushforward is rank one and
torsion-free. The normalization sequence gives $R^1\pi_*F=0$, as original branch
values may be prescribed locally. Its Euler characteristic is $\chi$.

\paragraph{Minimum formula.}
For an original side $A$, write $D_A$ for the divisor of active attachments to $A$
on the forest. Write $(\pi_*F)_A$ for restriction modulo torsion on the target.
The projected evaluation image gives
\begin{equation}\label{eq:min}
 \begin{aligned}
 \chi((\pi_*F)_A)
 &=\sum_{i\in A}\chi(M_i)-|D_A|+\chi(M)-h^0(M(-D_A))\\
 &=\min_{Q\subseteq E_{\rm exc}}\chi(F_{A\cup Q}).
 \end{aligned}
\end{equation}
Here $Q$ ranges over subsets of the exceptional vertices, interpreted as unions of
the corresponding components. The second line uses the forest formula with
$Q=E_{\rm exc}\sm R$. In fact the term for $R$ in that maximum is
$\chi(M)-\chi(M|_Q)-|D_A\cap R|$, leaving precisely $\sum_{i\in
A}\chi(M_i)+\chi(M|_Q)-|D_A\cap Q|$ in the minimum.

Choose a minimizing $Q$ containing every $E_p$ meeting only $A$ and none meeting
only $A^c$. Indeed for a tree of the first kind, adding a maximal connected
component $R$ of $E_p\sm Q$ changes the value by $\chi(F_R)-n_R\le0$. For the
second kind, dropping a maximal connected component $R$ of $E_p\cap Q$ changes it
by $-\chi(F_R)\le0$. Both inequalities use \eqr{bounds}. Purely exceptional
connected components of $A\cup Q$ may also be discarded.

Let $U_j$ run over the remaining connected components of $A\cup Q$ and set
$A_j=U_j\cap V$. Each $A_j$ touches $A^c$ downstairs. Otherwise every point
joining $A_j$ to another original component would have its whole exceptional tree
included, so every neighbor would lie in $A_j$, contradicting connectivity of $X$.
Hence $A_j$ is a side. Every connected component $Z$ of $Y\sm U_j$ touches $U_j$,
and is itself a side. Their nonempty original parts partition the connected
complement of $A_j$ and each touches $A_j$ downstairs. Applying the argument of
\lem{finite} to these parts, with empty parts contributing zero, gives
\[
       \chi(F_{U_j})\ge\chi-\sum_Z\lo_0(Z)\ge s(A_j),
       \qquad\sum_j s(A_j)\ge s(A).
\]
This proves semistability. If $A$ is degenerate and tight, all inequalities are
equalities. As in \lem{finite}, each $A_j$ and each $Z$ is degenerate, including
empty images, and $Z^c$ is tight. If $F$ is polystable it splits across all those
cuts. No active edge then crosses the boundary of any $U_j$. The resulting direct
summands push forward to sheaves supported respectively on $A$ and $A^c$, since a
summand supported entirely on exceptional components has zero pushforward by the
section bound. Hence $\pi_*F$ splits across $A$ and is polystable.
\end{proof}
\begin{proof}[Proof of \prp{finite}, families and finiteness]
We first justify pushforward in families, both for a fixed expansion and for the
relative assertion.
Work on a Noetherian affine parameter chart $T=\Spec R$ and over an affine open
$U\subseteq X$ with $U\times T=\Spec B$. A finite affine \v Cech complex for the
inverse image has $R$-flat terms and finite $B$-modules as cohomology by
properness. Formation of the complex commutes with base change. If its last
nonzero term is in positive degree, the cokernel $N$ of the last differential
satisfies $N\otimes_R\kappa(\mathfrak p)=0$ at each prime $\mathfrak p$ of $R$ by
fiberwise vanishing. At every prime $\mathfrak q$ of $B$ over $\mathfrak p$,
Nakayama's lemma gives $N_{\mathfrak q}=0$. The last differential is therefore
surjective, with $R$-flat kernel preserved by arbitrary base change. Truncating
and repeating proves flatness and base change in degree zero. This argument
applies to $s_1$ as well since $s_1\ge s_0$. The constructions agree on overlaps,
and the resulting map to the target space descends by \cite[Theorem~6.6]{Al}.

\paragraph{Finite fibers.} Fix $Y$. We prove that the map is injective on
polystable classes with fixed active graph and normalized multidegree. There are
only finitely many such types, by boundedness or directly by the two side
inequalities on cuts of a fixed spanning tree of the full graph. The upper bound
for a side uses the lower bound on its complement and the number of active
crossing edges. Subtree sums then bound each vertex label.

Fix a polystable $F$. An isolated exceptional vertex has $\chi(F_v)=0$ and
contributes no sections. At each other exceptional vertex with $m$ active
incidences, $r=\chi(F_v)$ lies strictly between $0$ and $m$. Evaluation on these
incidences gives an $r$-plane for which every $r$-column minor is nonzero, by
interpolation on $\PP^1$. In particular every single projection is onto, no
coordinate vector belongs to the plane, and its only diagonal symmetries are
scalars. The last assertion follows by comparing the products of the diagonal
entries on bases differing by one element.

These three properties persist on joining two such spaces across a common
coordinate, after rescaling it to make the gluing the identity. Use $A,B$ for the
two sets of remaining coordinates. If the spaces are $U\subset k^A\oplus k$ and
$V\subset k\oplus k^B$, the joined space is
\[
         W=\{(a,b): (a,t)\in U,\ (t,b)\in V\text{ for some }t\}.
\]
Single projections remain onto and no coordinate vector occurs, since $t$ is
determined by either side. For the symmetry statement, in $\pr_A U$ the subspace
with $t=0$ is precisely the set of $a$ with $(a,0)\in W$. A diagonal symmetry of
$W$ preserves this kernel and acts on its one-dimensional quotient by a scalar.
The same scalar is forced on the other side. This extends to symmetries of $U,V$,
proving the claim by induction.

Thus each active exceptional tree gives an evaluation space on its outside legs
with exactly scalar diagonal stabilizer. The normalized original bundles are
recovered by torsion-free restriction to each $X_i$, because each projection is
onto. After identifying these bundles, an isomorphism of pushforwards acts by
component scalars. Trivialize the internal gluing on each active exceptional tree,
possible because it is a tree. The remaining gluing ratios on its legs must then
act by a common scalar, which is absorbed by rescaling that tree. This identifies
the original sheaves upstairs. This argument only uses gluing data on the active
graph. Different active graphs and degrees give at most finitely many preimages.
The map is proper and quasi-finite, proving finiteness.
\end{proof}

Consequently if $L$ is ample on $J_X(s)$, its pullback to $J_Y(s_0)$ is ample.
\prp{nodal} now applies to $s_0$ and its refinement $s_1$.

\paragraph{Splitting at an original component.}
An original vertex $i$ is an \emph{articulation} if deleting it disconnects the
simple adjacency graph.
\begin{lemma}\label{lem:art}
For necessity it suffices to treat curves without an original articulation.
\end{lemma}
\begin{proof}
Suppose removing an original vertex $i$ disconnects the adjacency graph. Divide
the curve into two connected groups $A,B$ meeting along component $i$, with no
other cross adjacencies. The branches through any multiple point belong to a
single group. Take each group to contain at least one vertex other than $i$. Each
side avoiding $i$ lies in one group, and is a side of that group. Conversely such
a group side is a side of $X$. On $G=A$ or $B$, choose an integer $\chi_G$. For a
side $D$ of $G$ avoiding $i$ put
\[
          s_G(D)=s(D),\qquad s_G(G\sm D)=\chi_G+\delta(D)-s(D).
\]
This satisfies the axioms because adding the other group to the part containing
$i$ lifts each partition.

\paragraph{Choice of a fixed sheaf.}
Give $B$ characteristic $\chi_B$. In each connected component of $B\sm\{i\}$
retain only one incidence with $i$, separating the branch of $i$ at all its other
attachment points. This finite modification of $B$ is connected. Restrict the
condition on $B$ to it. Choose a polystable sheaf there and push it to $B$,
obtaining a polystable $G$ by \lem{finite}. For existence one may take a tree type
for the general refinement on a nodal expansion, contract by \prp{finite} and
specialize to the polystable representative. A sheaf of the chosen characteristic
on a single component is immediate.

Write $c_B=\chi_B-\chi(G_i)$ and prescribe $\chi_A=\chi-c_B$. We construct a
finite morphism $J_A(s_A)\to J_X(s)$. It suffices to give a construction on
semistable families which preserves polystability and is injective on polystable
classes.

\paragraph{Gluing.}
Given an $s_A$-semistable family $F$ on $A$ over $T$, we extend it to $X$ as
follows. At each $B$-attachment $p$ on
$i$ the curve $A$ is smooth. Flatness and fiberwise local freeness there imply
that $F|_{p\times T}$ is a line bundle. Retain $G$'s data away from $i$. At a
retained attachment identify the old branch fiber on $i$ with the new one by
tensoring the entire attached part by $F|_{p\times T}\otimes_k(G_i|_p)^\vee$
pulled back from $T$. There is just one such attachment per part. At a separated
attachment the $i$-coordinate is independent.

More precisely, at a retained point the module for $G$ is the inverse image of a
subspace of the sum of normalized branch fibers. Indeed it contains the conductor
times the normalized module, by generation over the normalization. Replace the
$i$-coordinate as above, with the other branch fibers twisted by the same line
ratio. Taking this inverse image is flat in families, since the quotient is a
vector bundle on the base.

The following Euler characteristic calculations are fiberwise, so no flatness of
$F_i$ in families is required. For every side avoiding $i$ the restriction is the
old one on its group, up to a base twist. Replacing the line at $i$ does not
change the dimensions of the local quotients. The total Euler characteristic is
$\chi_A+c_B$. Complements in $A$ gain $c_B$. For a side of $B$ avoiding $i$, its
complement gains $\chi(F_i)-\chi(G_i)+\chi_A-\chi(F_i)=\chi-\chi_B$. Splitting
across a tight cut is preserved since all the gluing added to its complement is at
$i$. This yields a morphism on good moduli spaces which is injective on polystable
classes by restriction to $A$, hence finite by properness. Interchange $A$ and $B$
to obtain a finite map also for the other group, possibly with a different choice
of its total. Both smaller spaces are projective. Induction on the number of
original components gives weights off $i$ on both groups. Fix $q_i$ by the total
and use complements.
\end{proof}
\section{A curve with one multiple point}\label{sec:point}
Suppose all original components meet at one point and there are no other
identifications. A tree expansion here gives only bridge constraints. Instead we
vary the allowed subspace of simultaneous branch values. We will use a single
torus character to test all the side inequalities.

\begin{prop}\label{prop:one}
For the one-point model of \sect{finite}, projectivity of $J_X(s)$ implies
\eqr{target} for some polarization.
\end{prop}
\begin{proof}
Number the components $1,\dots,n$ and assume $n\ge2$. Write $s(i)=s(\{i\})$ and
likewise for other set functions. Every proper nonempty subset is a side. If $i$
is a degenerate singleton, the three-part axiom gives
\[
 s(A\cup\{i\})=s(A)+s(i),\qquad
 \delta(A\cup\{i\})=\delta(A)
\]
for $\varnothing\ne A\subsetneq V\setminus\{i\}$. Delete $i$, retain thresholds on
proper subsets of the remainder, and subtract $s(i)$ from the total. The axioms
follow by adding $i$ to one part. Direct sum with a fixed line bundle of Euler
characteristic $s(i)$ on $i$ preserves semistability and polystability by these
formulas and gives a finite map by properness and recovery of the original sheaf
by restriction. Hence remove such singletons inductively, putting back $q_i=s(i)$.
One remaining component is trivial.

\paragraph{Grassmannian test.}
Now suppose all singletons are nondegenerate. Set
\[
 b_i=s(i)-1,\quad r=\chi-\sum_i b_i,\qquad m(A)=s(A)-b(A)
\]
and $m(\varnothing)=0,\ m(V)=r$. Thus $m(i)=1$, $m(A)+m(A^c)=r+\delta(A)$ on
sides, and adjoining one element increases $m$ by zero or one. Indeed subtracting
the integral weights $b_i$ leaves the three-part errors unchanged. The first
rounding inequality gives $m(A\cup\{i\})\le m(A)+1$, and its error is at most one.
For the final step use $m(V\sm\{i\})=r$. Thus $1\le r\le n-1$. If $B$ is a
degenerate side then
\[
                   m(B)<r,\qquad m(B)<|B|.
\]
The former follows by complementation. For the latter split off any singleton from
$B$. The remaining part must be nondegenerate and the sum has rounding error one.

Choose component line bundles $M_i$ with $\chi(M_i)=b_i+1$ and fixed branch
frames. Here $\Gr(r,n)$ parametrizes $r$-planes in $k^n$, and $\pr_A$ denotes
coordinate projection to $k^A$. For $H\in G=\Gr(r,n)$ let $F_H$ be the inverse
image of $H$ under branch evaluation $\bigoplus_i M_i\to k^n$ at the point. This
family is flat since the quotient is the universal quotient bundle supported at
the point. Restricting modulo torsion projects the space of values to $\pr_A H$.
Hence
\[
    \chi((F_H)_A)=\sum_{i\in A}(b_i+1)-(|A|-\dim\pr_A H)=b(A)+\dim\pr_A H .
\]
The semistable open $U$ consists of the planes of projection ranks at least
$m(A)$. The map $f:U\to J_X(s)$ is invariant under the diagonal torus
$T=(\GG_m)^n$.

\paragraph{Sharp tests.}
For a side $A$ take the columns indexed by $A$ general in a fixed $m(A)$-plane in
$k^r$, and the rest general in $k^r$. The row space $H_A$ of the resulting
$r\times n$ matrix has projection ranks
\[
      r_A(B):=\dim\pr_B H_A=\min\{r,|B|,m(A)+|B\sm A|\}\ge m(B).
\]
Indeed, the columns in $B\cap A$ span dimension $\min(|B\cap A|,m(A))$, and those
outside $A$ increase it up to $r$. All these open conditions hold simultaneously
over the infinite field $k$. Indeed $m(B)\le m(A\cap B)+|B\sm A|\le m(A)+|B\sm
A|$, and $m(B)\le\min(r,|B|)$. In particular $H_A\in U$ and $r_A(A)=m(A)$.

If $A$ is nondegenerate, $H_A$ gives a stable sheaf. Indeed for degenerate $B$
equality would require $m(B)=m(A)+|B\sm A|$. Then $C=A\cap B$ is nonempty and
$m(C)=m(A)$. This $C$ cannot be degenerate, since a proper degenerate $C\subset A$
gives $m(A)=m(C)+m(A\sm C)>m(C)$. Thus $C\subsetneq B$, and degeneracy of $B$
forces
\[
   m(B)=m(C)+m(B\sm C)-1\le m(A)+|B\sm A|-1,
\]
a contradiction.

\paragraph{Separating a minor.}
For an $r$-element set $I$ write $p_I$ for the corresponding Pl\"ucker coordinate.
We construct a closed subset $Z_I\subset J_X(s)$ containing $f(H)$ when $p_I(H)=0$
and missing $f(H)$ whenever $H$ gives a polystable sheaf with $p_I(H)\ne0$.

Write $x_i$ for the marked point on component $i$ and $g_i$ for its genus. Choose
a degree $g_i-1$ line bundle $D_i$ with no sections. For $g_i>0$ the Abel map
$\operatorname{Sym}^{g_i-1}(X_i)\to\Pic^{g_i-1}(X_i)$ sends a divisor $D$ to
$\OO_{X_i}(D)$. Its image has dimension at most $g_i-1$, whereas the target has
dimension $g_i$. For genus zero take $\OO(-1)$. Riemann--Roch gives $H^1(D_i)=0$,
so evaluation identifies $H^0(D_i(x_i))$ with the fiber at $x_i$. Choose a line
bundle $N$ by gluing component bundles satisfying
\[
       M_i\otimes N_i=
       \begin{cases}D_i&i\in I,\\ D_i(x_i)&i\notin I.\end{cases}
\]
For the sheaf $F_H$ determined by $H$, its twisted sections form the kernel of
$k^{I^c}\to k^n/H$. Consequently $h^0(F_H\otimes N)>0$ exactly where $p_I(H)=0$.

The condition $h^0(F\otimes N)>0$ is closed on the semistable stack by
semicontinuity. In fact, on a scheme atlas the derived pushforward is locally a
bounded complex $(K^\bullet,d^\bullet)$ of finite free modules compatible with
arbitrary base change \cite[Tag~0B91(2)]{St}. On each fiber
\[
        h^0=\rk K^0-\rk d^{-1}-\rk d^0
\]
is upper semicontinuous by the determinantal rank conditions. Its image $Z_I$,
given the reduced structure, is closed by \cite[Theorem~4.16(ii)]{Al}. If the
polystable representative has no
such section, the whole fiber avoids this locus. Indeed, existence of a section
persists under specialization to the representative. This gives the asserted
separation.

\paragraph{One linearization.}
For an ample line bundle $P$ on $J_X(s)$ choose $a>0$ so that $P^a$ and every
$\mathcal I_{Z_I}P^a$ are generated by global sections. Use finite generating
sets, viewing all their members as sections of $P^a$. Pull them back to $U$. Since
$f$ is invariant, the pullback has a torus linearization making all the sections
invariant.

The bundle extends to the Grassmannian $G$ by taking the closure of a divisor,
since $G$ is smooth. Its Picard group is generated by $\OO_G(1)$. Indeed the big
cell is affine space and its complement is the irreducible divisor of a single
maximal minor. This divisor parametrizes planes meeting a fixed coordinate
$(n-r)$-plane nontrivially. Marking a line in that intersection gives an
irreducible Grassmann bundle over projective space surjecting onto the divisor,
and the determinant has a simple zero at a general point of corank one.

The linearization extends as well. Relative to the standard one on the resulting
power of $\OO_G(1)$, it is given by a unit on $T\times U$ which is one at the
identity. Over the function field of $U$ a Laurent polynomial unit is a scalar
times a character. Normalization at the identity removes the scalar, and equality
holds on all of $T\times U$ by density. Now twist by a common effective divisor on
$G\sm U$ to clear the poles of the chosen sections, adding one extra copy of each
boundary prime divisor. Those divisors are torus invariant since the torus is
connected. Use their natural linearizations for which the canonical sections are
invariant. Normality extends the sections across codimension at least two. Each
section from $\mathcal I_{Z_I}P^a$ now vanishes on all of $V(p_I)$, since this
irreducible divisor either meets $U$ densely or is a boundary divisor.

\paragraph{Testing the weight.}
Write the common extension as $\OO_G(l)$ with character twist $\mu\in\ZZ^n$,
meaning that $t\in T$ acts on the extra factor by $\prod_{i=1}^n t_i^{\mu_i}$,
where $\OO_G(1)$ is the dual of the tautological determinant. Scalar matrices act
trivially on fibers over $U$, so $\sum_i\mu_i=lr$. Put $\mu(A)=\sum_{i\in
A}\mu_i$. For a fixed side $A$ take the one-parameter subgroup multiplying the
coordinates in $A$ by $t$ and fixing the others. At $H_A$ choose a nonzero minor
$p_B$ with $|B\cap A|=m(A)$, possible by the rank formula. This is the highest
power of $t$ occurring among the nonzero minors. Thus $p_B$ is nonzero also at the
limit as $t\to\infty$.

Choose an invariant section nonzero at $H_A$. In the frame $p_B^l$ on this chart
its coefficient along the orbit is its value at $1$ times
\[
                         t^{\mu(A)-l m(A)} .
\]
Indeed the natural section $p_B$ has character $-\one_B$ under the action on
sections. Regularity at infinity gives $\mu(A)\le l m(A)$.

If $A$ is nondegenerate, some nonzero minor $p_I$ at $H_A$ uses fewer than $m(A)$
columns in $A$, since $r_A(A^c)\ge r+1-m(A)$. This minor vanishes at the limit. By
stability and the separating property we can choose a section from $\mathcal
I_{Z_I}P^a$ nonzero at $H_A$. Its extension vanishes at the limit, so $\mu(A)< l
m(A)$. Applying this to singletons gives $lr=\sum_i\mu_i<nl$, whence $l>0$ since
$r<n$. Finally $q_i=b_i+\mu_i/l$ has sum $\chi$. The two complementary bounds give~\eqr{target}.
\end{proof}

\section{Specialization of gluing curves}\label{sec:change}
Fix an ample line bundle $\mathcal A$ on $J_X(s)$ and a general refinement $s^+$
on $X$. For each expansion use $s_0,s_1$ of \sect{expand}. By \prp{finite} and
\prp{nodal} the degrees of $\mathcal A$ pulled back to the fine space give weights
on the expanded graph. For a side $D$ on an expansion write $q(D)$ for the sum
over all its vertices, original and exceptional. The weights on cuts with two or
more crossing edges are determined by \eqr{average}.

\begin{lemma}[Splitting an exceptional vertex]\label{lem:change}
Split one exceptional vertex $v$ into two vertices $v_1,v_2$ joined by a new edge
$u$, distributing the incident branches between them so that the result is still
an expansion. Let $c$ contract $u$. If $D$ is a side of the old graph with at
least two crossing edges, then
\begin{equation}\label{eq:split}
                     q_{\rm new}(c^{-1}D)=q_{\rm old}(D).
\end{equation}
\end{lemma}
\begin{proof}
Take a spanning tree on each part of the cut and two crossing edges. This gives a
spanning unicycle $H$ in which $D$ is a full arc. At the split fiber retain $u$ as
well, obtaining a unicycle $H'$. The lifted cut is still a full arc. We compare
the summands of \eqr{average}.

\paragraph{The family.}
The degrees for fixed combinatorial data are constant as the distinct markings on
a rational component move. Their configuration space is connected. Locally choose
frames at the sections and glue along a spanning tree. On the remaining cycle edge
use the gluing scalar, extending at zero and infinity by the two branch equations
of \sect{nodal}, with the edge chosen at each end as prescribed by the two
incident tree cubes. On the torus these presentations agree modulo vertex scalars.
They give local families of maps from $\PP^1$, so the degree is constant.

We can therefore specialize by colliding the marks assigned to one of the two new
components and blowing up the collision. Choose distinct first-order directions to
realize the markings on the bubble. Near the new node the blowup has local
equation $xy=\tau$ for a uniformizer $\tau$ of the base. Glue in the constant
components along the marked sections,
then partially normalize the persistent nodes outside $H$. We obtain a proper
nodal family over a smooth pointed curve. It is projective locally on the base, by
gluing line bundles positive on every component. On the blown-up piece one can use
a sufficiently high pullback of $\OO(1)$ twisted by minus the exceptional divisor.
The fine thresholds restrict by \lem{finite} and are compatible with contraction
since the original vertices on a side do not change. For every specialization, a
side of the generization has threshold equal to that of its inverse image in the
special graph. This is the relative compatibility of \cite[Definition~4.24]{F}.
Its relative Jacobian is proper by \cite[Theorem~6.6 and Corollary~6.18]{F}.
Pushforward along the finite partial normalization preserves flatness over the
parameter scheme and commutes with base change. By \lem{finite} this pushforward
takes the restricted semistable locus into the full one fiber by fiber. Composing
with the relative contraction of \prp{finite} gives a map to $J_X(s)$.

\paragraph{The special cycle.}
Fix the bundles on the original components. For an allowed label $\alpha$ on the generic fiber
let $S_\alpha$ be the reduced closure of its gluing orbit in this relative
Jacobian. Over the local discrete valuation ring it is flat, since it is integral
and dominates the base. For a special label $\alpha'$ on $H'$ put
\[
 (c_*\alpha')_v=\alpha'_{v_1}+\alpha'_{v_2}-1,\qquad
 (c_*\alpha')_w=\alpha'_w\quad(w\ne v).
\]
Every allowed label on $H'$ contracts to an allowed label on $H$ by \eqr{euler} applied to
the inverse images of sides. We claim that the special one-cycle of $S_\alpha$
consists precisely of the completed orbits with $c_*\alpha'=\alpha$, each with
multiplicity one.

First work in the line bundle locus. The degrees on unsplit components and the sum
of the degrees on the splitting pair are locally constant. In this locus fixing
the original bundles is a closed condition, by separatedness of their Picard
varieties. With these bundles fixed and the contracted degrees prescribed, the
locus is smooth of relative dimension one near each special line bundle. Indeed
the bundles of the required degrees on the varying rational piece extend locally
by divisors on smooth sections of the two components. On a rational tree a line
bundle of given multidegree is unique up to isomorphism. After shrinking around
the chosen multidegree, any two such extensions differ by a bundle from the base,
by cohomology and base change applied to their ratio and the evaluation map.
Trivialize those base lines locally. The moving tree is connected with
$h^0(\OO)=1$ on each geometric fiber, so only one scalar acts on that
entire piece. Gluing at the persistent nodes modulo component scalars leaves one
invertible parameter, since the contracted graph is $H$. This gives the local
product with $\GG_m$ in the locus just described, also at a split bundle. Flatness
makes its generic fiber dense, and this fiber is the given orbit. This proves the
claim at the generic points of all line bundle orbits, including the
multiplicities.

\paragraph{Limits with a nonfree node.}
A simple sheaf (one with only scalar endomorphisms) on the special unicycle which
is not invertible breaks exactly one
cycle edge, since its free graph must be connected. This edge can be $u$. It
suffices to consider closed points, since any additional curve over $k$ would have
infinitely many. Over a dense open of the base the chosen family of gluing orbits
is open in its closure. In an \'etale chart take a curve through a lift of the
given point whose generic point lies in that open. Such a curve is obtained by
cutting the surface through the point while avoiding the finitely many boundary
curves. Normalizing this curve at a point above the lift gives a trait, the
spectrum of a discrete valuation ring, on which to study the limit. A smooth
marking on a constant original component removes the scalar ambiguity of the
family. Indeed tensoring the universal sheaf on the gerbe by the inverse of its
fiber there gives trivial scalar action and descends it.

On a constant original component $C_i$ remove only the marking $p$ of the broken
edge if it is incident there. There is at most one such marking, since the
expanded graph has no self-loop on an original component. Everywhere else the
family restricts to an invertible sheaf, by flatness and fiberwise local freeness.
Its ratio with the fixed bundle $M_i$ is generically trivial on this cylinder over
the trait. The cylinder is regular and its special fiber is its only vertical
prime divisor, which is principal. The ratio is therefore trivial. On the complete
component the normalized limiting bundle of tree label $a_T$ must be
\[
                    M_i\big((a_{T,i}-\alpha_i)p\big)
\]
if the marking was removed, and $M_i$ otherwise. The exceptional bundles are fixed
by their degrees. Each tree label consequently gives at most one point since a
tree has no gluing parameter. There are only finitely many tree labels, proving
that there are no additional vertical curves.

\paragraph{Conservation of degree.}
On the proper flat family $S_\alpha$ the difference of Euler characteristics of
the pulled-back bundle and the structure sheaf is constant \cite[Tags 0CTM and
0D1Z]{St}. On a curve this difference is the sum of the degrees on its reduced
components, counted with generic lengths. Indeed, filtering the structure sheaf
generically by the component fields and extending the filtration leaves only
finite-length corrections, which cancel in the difference. The same argument
allows normalization of each component. On each component the gluing scalar gives
the torus coordinate on its dense open orbit. Its normalization is therefore
$\PP^1$, with the parameter used to define the gluing degree. Thus
\begin{equation}\label{eq:conservation}
                    \ell_\alpha=\sum_{c_*\alpha'=\alpha}\ell_{\alpha'}.
\end{equation}
The restrictions to $D$ and $c^{-1}D$ have equal Euler characteristic for these
labels, by \eqr{euler}. Summing \eqr{conservation} shows that both numerator and
denominator of the weighted mean in \prp{nodal} agree. This proves \eqr{split}.
\end{proof}

\section{Effective weights on rational chains}\label{sec:chains}

\paragraph{The choice of a chain.}
Assume now that there is no original articulation. The irreducible case is
immediate. If there is only one multiple point use \prp{one}. Assume henceforth
that there are at least two multiple points. Every bridge of the incidence graph
$B_X$ is incident with an original leaf (a vertex of degree one). Indeed, if the
component endpoint had another incidence, its removal would separate original
components. At each $p$, call a branch at $p$ a port and the edge attaching it to
the expansion a leg. There are two ports whose original vertices lie in the same
connected component of $B_X-p$. Indeed, a point with no such pair would have only
bridge legs, hence only original leaves, exhausting the connected graph. Call such
a pair $a,b$ anchors.

For two ports use a single exceptional vertex. If $m$ denotes the number of ports
and $m\ge3$, put the $m-2$ other ports in any order on a chain of $m-2$
exceptional vertices, one per vertex. Attach $a,b$ at opposite ends. Every chain
edge is on a cycle via the exterior path. Only leaf legs are bridges. Removing any
exceptional vertex with no attached original leaf leaves the graph connected.
Indeed the exterior path joins the two directions, and a third leg, if present, is
not a bridge. Its port therefore reaches a different port away from $p$ and
connects to one of the two directions.

An exceptional vertex $v$ with connected complement has weight zero. Indeed it is
a degenerate singleton of threshold zero for $s_0$, so \prp{nodal} applies.

For each nonleaf original $i$ set $m_i=q_i$. In these chains each vertex has at
most one attached leaf since the anchors are nonleaves. For a leaf $i$ attached to
$v_i$ give it the effective weight
\[
                         m_i=q_i+q_{v_i}.
\]
These weights have total $\chi$. Nonleaf original weights are independent of all
expansions. Indeed for such an original its edges are nonbridges. Each component
of its complement is a side with at least two crossing edges. Apply \eqr{split} to
these sides, passing through the common expansion with just one vertex over each
point. All intermediate expansions have positive periods by \prp{nodal} and
\prp{finite}. The same comparison for $\{i,v_i\}$ works because the pair has
connected complement and two crossing edges. It applies to any contraction or
expansion disjoint from the pair. In particular, changes at other singularities
and swaps of two other non-anchor ports preserve $m_i$, by contracting the edge
between the swapped vertices.

\begin{lemma}[Interchanging neighboring attachments]\label{lem:swap}
For fixed anchors, interchanging two consecutive non-anchor ports on a chain
preserves all effective weights.
\end{lemma}
\begin{proof}
By the preceding argument it remains to check the weight of a leaf $i$ involved in
the swap. Write $j$ for the other port and $v_i,v_j$ for the corresponding
exceptional vertices.

Collapse the edge between $v_i,v_j$ to a four-marked vertex $v$ with chain
directions $L,R$ and ports $i,j$. Use a spanning unicycle through the whole chain
and an exterior path. If $j$ is a nonleaf, omit its leg, which is possible since
deleting it leaves a connected graph containing this cycle. In either case the new
edge is included in the lifted unicycle. On either refinement let $\alpha$ denote
the contracted label, and let $\alpha'$ range over the allowed labels of the
lifted unicycle. Then \eqr{average} gives
\begin{equation}\label{eq:leaf}
                  m_i=s^+(i)-1+\frac{\sum_{\alpha'}d_i\ell_{\alpha'}}
                                               {\sum_{\alpha'}\ell_{\alpha'}},
                  \qquad d_i=\alpha'_{v_i}-1.
\end{equation}
Here $d_i$ is the degree on the rational component $v_i$. Indeed the single
attachment in the unicycle forces $\alpha'_i=s^+(i)$, and
$\chi(I_{\{i,v_i\}})=\alpha'_i+\alpha'_{v_i}-1$. First suppose $j$ is a nonleaf.
With its leg omitted, its exceptional vertex has two active edges. Its Euler
characteristic is one or two by the $s_1$ inequalities. In the latter case
arbitrary values at these two nodes extend, so the gluing parameter is forgotten
on contraction. Equivalently a degenerate $s_0$ arc is tight on the other side and
\lem{survive} applies. Thus on each positive-degree orbit this component has
degree~zero. Hence $d_i=\alpha_v-1$ there. The specialization formula
\eqr{conservation} proves invariance. It remains to compare two leaves.

\paragraph{Comparing two leaves.}
Both $i,j$ are leaves. Let $H$ be the unicycle just chosen with the collapsed
vertex $v$. Use the family of four-marked rational curves with coordinate $x$,
marks
\[
              L=0,\qquad R=\infty,\qquad i=1,\qquad j=t.
\]
Blow up the three collisions over $t=0,1,\infty$ in $\PP^1_x\times\PP^1_t$. At
zero we have $Lj\mid iR$, at infinity $Li\mid jR$. The family at one has a tail
with $i,j$. All the other components and attaching points are constant. Work in
the relative Jacobian of the partial normalization of \sect{change}.

For an old label put $d=\alpha_v-1$. Over zero and infinity set
$d_j=\alpha'_{v_j}-1$, so $d_i+d_j=d$. To see the bounds on these degrees let $B$
be the connected remainder after removing the pair $\{i,v_i\}$ from the lifted
unicycle. Its cut has two cycle edges, so
\[
 \chi(I_B)=s^+(V\sm\{i\})+\epsilon,\quad \epsilon\in\{0,1\},\qquad
 \alpha'_{v_i}=\chi+3-s^+(i)-\chi(I_B)=2-\epsilon.
\]
The three subcurves $i,v_i,B$ have three gluing nodes between them, giving the
middle calculation. Applying the same argument to $j$ gives $d_i,d_j\in\{0,1\}$. Every
old label has a special component by properness and flatness. For $d=0$ or $2$ the
value of $d_i$ is forced, so \eqr{conservation} gives identical contributions to
the numerator of \eqr{leaf}. For each label with $d=1$, normalize the integral
orbit closure $S_\alpha$ of \sect{change} over $\PP^1_t$. We compute a principal
divisor on this proper surface.

\paragraph{The gluing coordinate.}
Here $L,R$ denote the two marked directions of the cycle at $v$. Write $\mathcal
A$ for the ample line
bundle on the original moduli space. Use the same orientation from $L$ through $v$
to $R$ around the cycle for all labels. Let $z$ be the product of the gluing
scalars in this orientation, a rational coordinate on the generic gluing torus.
Use constant frames on the fixed components. At $v$ use the standard frames of
$\OO_{\PP^1_x}(1)$ at $0,\infty$. More precisely a gluing scalar sends the chosen
frame at the source to that scalar times the frame at the target. This scalar is
the reciprocal of the branch-value ratio $f_{\rm tail}/f_{\rm head}$ used in
\sect{nodal}. Thus at $L$ the moving frame is a target and at $R$ it is a source.
Put $y=t/z$.

At a generic point of a vertical orbit over zero, with bubble degree $b=d_j$, use
the reference extension $\OO(1)(-bE_0)$ on the blown-up family, where $E_0$ is the
bubble. The moving frame at $L$ is multiplied by $t^b$ up to a unit, and that at
$R$ is unchanged. Since the gluing scalar in extending frames is a unit, the
scalar in the original frames has order $b$ at this incoming edge. The outgoing
edge at infinity gives the opposite frame change. In particular $\ord_0(z)=b$ and
$\ord_\infty(z)=-b$, with $b$ the bubble degree at the respective divisor. Hence
\[
             \ord_0(y)=1-b=d_i,\qquad
             \ord_\infty(y)=-1+b=-d_i.
\]
Here $\ord_0$ and $\ord_\infty$ refer to orders at the generic points of the
corresponding vertical orbit closures. At infinity $b$ is the degree on the $Rj$
bubble, with base parameter $1/t$. Over one the bubble meets neither $L$ nor $R$.
There and at every finite nonzero parameter the order is zero.

To justify the frames, the normalization is finite and an isomorphism on the
smooth open orbits. It contributes no extra vertical curves. The multiplicity-one
assertion in \sect{change} says that the base parameter $\tau$ is a uniformizer at
the vertical generic point. After passage to this local trait the moving surface
is regular at the node, with local equation $uv=\tau$ up to a unit. If $E'$ is the
bubble and $C'$ the strict transform, then $E'+C'=\operatorname{div}(\tau)$ and
$\OO(E')|_{E'}$ has degree $-1$. The ratio of the actual and reference extensions
is given by a vertical divisor $aE'+cC'$ because they agree generically. Its
degree on $E'$ is $c-a=0$. Hence the two frames change by a common scalar and
units, leaving the calculated orders unchanged.

\paragraph{Cancellation.}
On each normal proper surface let $f$ denote its map to $J_X(s)$. We have
\[
             \sum_D\ord_D(y)\deg_D f^*\mathcal A=0,
\]
where $D$ runs over the prime divisors and $\ord_D$ denotes the valuation of their
local discrete valuation rings. This is the intersection of a principal
divisor with an invertible sheaf, followed by degree \cite[Tags 0EQW and
0ESF]{St}. Smoothness of the surface is unnecessary.

Sum over all labels with $d=1$. The two horizontal divisors in the support lie
over the zero and pole of $z$ on the generic orbit completion. Each maps finitely
and birationally to $\PP^1_t$, hence is a section. At a broken oriented edge $e$,
the limit $z=0$ subtracts a point on the head branch, with coefficient $-1$ in
$\operatorname{div}(y)$. The limit $z=\infty$ subtracts a point on the tail
branch, with coefficient $+1$. These are the two incidences of the tree $T_e$ in
\lem{period}.

If $e$ misses $v$, the two adjacent labels have the same entry at $v$, so both are
included whenever one is. The two endpoint maps to $J_X(s)$ differ at most by
translation by a fixed element of $\Pic^0(X)$. Indeed the normalized original
bundles differ by fixed degree-zero twists. These glue to a line bundle on $X$,
and its pullback is trivial on the exceptional trees. The tree gluings carry no
parameter, so the two families agree after this twist and pushforward by the
projection formula. Agreement on the generic fiber extends by separatedness. Since
the degree is unchanged by the action of the connected group $\Pic^0(X)$, their
contributions cancel.

If $e$ meets $v$, only three active markings remain on that component. The
inactive branch imposes no evaluation constraint, and any two ordered triples of
distinct points on a rational curve are projectively equivalent. Thus the pushed
class is constant on a dense open of the base and the horizontal degree is zero.
The vertical contributions now give the following identity. On each side sum over
the labels $\alpha'$ in the indicated fiber for which $(c_*\alpha')_v=2$,
\[
              \sum_{t=0,\ d=1}d_i\ell_{\alpha'}
              =\sum_{t=\infty,\ d=1}d_i\ell_{\alpha'} .
\]
Together with the cases $d=0,2$ and \eqr{leaf} this proves invariance of $m_i$.
\end{proof}
\section{Realizing all sides with one polarization}\label{sec:assembly}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Assume $J_X(s)$ is projective. By \lem{finite} and \lem{art} we may use the model
of \sect{finite} without original articulations. If $X$ is irreducible take its
sole weight to be $\chi$. The one-point case follows from \prp{one}. Otherwise fix
the ample bundle and refinement of \sect{change}.

\paragraph{Independence of anchors.}
Every permutation of the non-anchor ports is a product of adjacent swaps, so
\lem{swap} proves independence for fixed anchors. Two different pairs can be
oriented so that they are both anchor pairs for the very same chain. For disjoint
pairs place their two left ports at the first vertex and the two right ports at
the last. For overlapping pairs and at least four ports, place the common port and
any remaining port at one end and the two distinct ports at the other. Fill any
unused positions arbitrarily. For three ports there is only one vertex, and for
two there is only one pair. Reversing a chain with its anchors changes nothing.
Thus for the fixed ample bundle and refinement the effective weights are
independent of the chains, markings and anchors. Denote them by $w_i$.

\paragraph{Lifting a prescribed side.}
Color the original components by membership in $A$ or $A^c$, for a fixed side $A$
of $X$. We choose an anchored chain and colors on its exceptional vertices at each
point $p$. Every exceptional vertex with an attached leaf must have that leaf's
color.

If all ports have one color, use that color throughout. Otherwise group ports
according to connected components of $B_X-p$. If a group has both colors, choose
opposite-colored anchors in that group. Put all non-anchor ports of the first
color before those of the second, and color their vertices accordingly. A color
represented only at its anchor needs no connecting exceptional vertex. For a point
with only two opposite ports, color its single exceptional vertex arbitrarily.
Neither port can be a leaf in this case, since $p$ is on a cycle.

In the remaining case every group is monochromatic. Choose anchors in one group
with at least two ports, say red. Put all other red ports first, then all blue
ports, and color their vertices accordingly. The blue vertices form a connected
segment. In fact every original in the chosen group is red. If it contained a blue
original, a blue path from it to a blue port in another group would have to leave
the chosen group through a blue port at $p$, which it lacks. Here we use
connectedness of both colors and the presence of both colors among the ports. The
red anchors are therefore connected outside $p$ using only red originals. This
supplies the connection to the last red anchor even when the last vertex of the
chain is blue.

\paragraph{Simultaneous connectivity.}
To make this last assertion simultaneous, replace the points one at a time,
starting with the incidence description in which each point can connect any two
ports of the same color. Before replacing $p$, the exterior red connection in the
last case persists. All points along a path inside its red group distinct from $p$
have exclusively red ports, so every replacement there connects them. Consequently
no same-color connectivity between originals is lost. Every newly colored
exceptional vertex joins an original of its color, directly or along a
monochromatic chain. Hence the two colored sets give a side $D$ in the final nodal
expansion.

On this expansion apply \prp{nodal} to $s_0$, using the ample bundle
from \prp{finite}. Every exceptional vertex without a leaf has weight zero. Each
other vertex was grouped with its leaf, so
\[
        q(D)=\sum_{i\in A}w_i,\qquad
        s_0(D)=s(A),\qquad \delta_0(D)=\delta(A).
\]
The nodal conclusion therefore reads
\[
\begin{cases}
 \sum_{i\in A}w_i=s(A),&\delta(A)=0,\\
 s(A)-1<\sum_{i\in A}w_i<s(A),&\delta(A)=1.
\end{cases}
\]
These are the same $w_i$ for every $A$, and they sum to $\chi$. This proves
\eqr{target} in the absence of original articulations. The reduction at the start
of the proof gives necessity for the original curve. Sufficiency and the
rationality assertion were established in \sect{intro}.
\end{proof}

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and
check proofs, verify calculations, and draft and revise the manuscript.
The author takes full responsibility for the content of this paper.

\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}